%% file: main.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=28mm,bottom=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,enumitem,booktabs}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{26,59,84}
\definecolor{accent}{RGB}{20,89,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  pdftitle={A mean-square estimate for the binary Goldbach problem under Dirichlet GRH},
  pdfauthor={Tianbao Zhou, Lutong Zou, Kairui Yang, Xu Miao, Tong Yang}]{hyperref}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\Z}{\mathbb Z}
\newcommand{\e}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\lsim}{\lesssim}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\begin{center}
  {\color{accent}\small\scshape Analytic number theory\quad$\cdot$\quad MSC 11P32, 11L07, 11M26\par}
  \vspace{12pt}
  {\LARGE\bfseries\color{ink} A mean-square estimate for the binary\\[3pt]
  Goldbach problem under Dirichlet GRH\par}
  \vspace{15pt}
  \input{authors}
  \vspace{8pt}
  {\small 13 December 2026\par}
\end{center}
\begin{abstract}
Assume the generalized Riemann hypothesis for Dirichlet $L$-functions.
We prove that the sum of the squared errors in the Hardy--Littlewood
prediction for the von Mangoldt convolution on $(X,2X]$ is
$O_\varepsilon(X^{19/8+\varepsilon})$ for every $\varepsilon>0$.
It follows that at most $O_\varepsilon(X^{3/8+\varepsilon})$ even integers
in $[4,X]$ are not sums of two primes. The main estimate is a fourth
moment of the discrepancy of a smooth exponential sum on Farey arcs.
A bilinear estimate reduces a possible excess to products with five
large factors. We extract a prime from one factor and count coincidences
between dilates at the original large values. Exchanging the two pairs of
prime labels gives a graph in which paths of length two between popular
endpoints admit a common rational approximation. Counting the same paths
from their middle vertices gives the required fourth moment.
We also give a Lean 4 formalization of both conditional bounds.
\end{abstract}

\input{src/introduction}
\input{src/grid}
\input{src/grouping}
\input{src/samples}
\input{src/graph}
\input{src/paths}
\input{src/transfer}
\input{src/exceptional}

\input{src/references}
\end{document}

%% file: authors.tex
{\small\textsf{AI tools}\quad GPT, Claude, Gemini\par}
\vspace{7pt}
{\large
\href{https://orcid.org/0009-0003-8457-0296}{Tianbao Zhou}$^{1}$\quad
\href{https://orcid.org/0009-0006-5738-5345}{Lutong Zou}$^{2}$\quad
\href{https://orcid.org/0009-0005-6853-9998}{Kairui Yang}$^{1}$\quad
\href{mailto:miaoxu@zetyun.com}{Xu Miao}$^{3}$\quad
\href{https://orcid.org/0000-0003-2402-5854}{Tong Yang}$^{1,*}$\par}
\vspace{3pt}
{\small\itshape The first three authors share equal authorship.\par}
\vspace{5pt}
{\small $^{1}$Peking University\qquad
$^{2}$Harvard University\qquad
$^{3}$DataCanvas Inc.\par
Xu Miao\enspace\href{mailto:miaoxu@zetyun.com}{\texttt{miaoxu@zetyun.com}}\qquad
$^{*}$Corresponding author\enspace
\href{mailto:yangtong@pku.edu.cn}{\texttt{yangtong@pku.edu.cn}}\par}
{\footnotesize ORCID\enspace
Tianbao Zhou \href{https://orcid.org/0009-0003-8457-0296}{0009-0003-8457-0296}\quad
Lutong Zou \href{https://orcid.org/0009-0006-5738-5345}{0009-0006-5738-5345}\par
Kairui Yang \href{https://orcid.org/0009-0005-6853-9998}{0009-0005-6853-9998}\quad
Tong Yang \href{https://orcid.org/0000-0003-2402-5854}{0000-0003-2402-5854}\par}

%% file: src/introduction.tex
\section{The problem and the estimate}
Write $\Lambda$ for the von Mangoldt function. We count ordered
representations, including prime powers, by
\[
 R(n)=\sum_{\substack{j+k=n\\j,k\ge1}}\Lambda(j)\Lambda(k).
\]
For $n\ge1$ the singular series is
\[
 \mathfrak S(n)=\sum_{q\ge1}\frac{\mu(q)^2 c_q(n)}{\varphi(q)^2},
 \qquad
 c_q(n)=\sum_{\substack{a\bmod q\\(a,q)=1}}\exp(2\pi i an/q).
\]
Here $\mu$ is the M\"obius function and $\varphi$ is Euler's totient.
We take Dirichlet GRH to mean that every nontrivial zero of every
primitive Dirichlet $L$-function, including the Riemann zeta function,
has real part $1/2$.

\begin{theorem}\label{thm-main}
Assume Dirichlet GRH. For each $\varepsilon>0$ and $X_0\ge 2$,
\begin{equation}\label{intro-main}
 \sum_{X_0<n\le 2X_0}\big|R(n)-n\mathfrak S(n)\big|^2
       \ll_{\varepsilon} X_0^{19/8+\varepsilon}.
\end{equation}
\end{theorem}

The sum runs through all integers in the interval. An immediate
consequence for even integers is the following estimate.
\begin{corollary}\label{intro-exceptions}
Under the same hypothesis, the number of even integers in $[4,X]$
that are not sums of two primes (possibly equal) is $O_\varepsilon(X^{3/8+\varepsilon})$.
\end{corollary}

\subsection{Mean squares and averages}
Hardy and Littlewood \cite{HL} related the exceptional set in the binary
Goldbach problem to a mean square for the error in the singular series
prediction. Goldston \cite{Goldston} revisited their argument and its
logarithmic losses. For comparison, the bounds just before and in
\eqref{a-low} give $\sup |D|^2\lsim Q^3$ and $\int |D|^2\lsim Q^2$.
Multiplying gives $\int |D|^4\lsim Q^5$, hence the exponent $5/2$
in the mean square by Section~\ref{f-section}. The exponent $19/8$
saves $1/8$ over this calculation. The power inequalities in the
final path count have an exact threshold at $19/4$. On the closed
boundary, $u=\sigma=1/20$ and $w=d=e_0=\pi_0=\xi=0$ give $z_*=3/2$
and zero saving in the second term of that count. This is a statement
about the inequalities. We do not assert that the boundary is attained
by the prime sum. The argument retains $\varepsilon$ and gives no
larger fixed saving.

With the von Mangoldt weights used here, Montgomery and Vaughan
\cite{MVError1973} proved that
$\sum_{n\le X}|R(n)-n\mathfrak S(n)|^2\gg X^2\log^2 X$
for arbitrarily large $X$. Aquila \cite[Theorem~1]{Aquila} states a
lower bound of this order for every sufficiently large $X$, also for
our weights and main term, on $(X/1000,X]$ separately in the classes
$2,4\bmod 6$.
Perelli \cite{Perelli1996} obtained an
unconditional mean-square estimate at polynomial arguments. Taking
the identity polynomial gives an upper bound of
$O_A(X^3(\log X)^{-A})$ on $(X,2X]$ for every fixed $A>0$.
Bauer \cite{Bauer2022} obtained an asymptotic for the variance of
Goldbach representation counts in arithmetic progressions.

For the first moment $\mathcal G(X)=\sum_{n\le X}R(n)$, Fujii \cite{Fujii1991}
proved $\mathcal G(X)=X^2/2+O(X^{3/2})$ under the Riemann hypothesis.
Bhowmik and Ruzsa \cite{BR2018} showed that any fixed power saving
over $X^2$ in the remainder implies a zero-free
half-plane $\Re s>1-\delta$ for $\zeta$, with some $\delta>0$.
After subtracting $X^2/2$ and the term
$-2\sum_\rho X^{1+\rho}/(\rho(1+\rho))$ from the nontrivial zeta
zeros, Bhowmik and Schlage-Puchta \cite{BSP2010} bounded the remainder
under the Riemann hypothesis by $O(X\log^5 X)$.
Languasco and Zaccagnini \cite{LZ2012} reduced the logarithmic
exponent to three. Bhowmik, Ramar\'e and Schlage-Puchta
\cite{BRSP2016} study oscillations of the remainder by Tauberian methods.

In their unconditional formula for $\mathcal G(X)$, Goldston and Suriajaya
\cite{GS2023} integrate the square of a damped exponential sum with
coefficients $\Lambda(m)-1$ against a kernel.
For Ces\`aro means of order $k>1$, Languasco and Zaccagnini
\cite{LZ2015} isolated a double sum over zeta zeros. Br\"udern,
Kaczorowski and Perelli \cite{BKP2019} used a double Mellin transform
to obtain an explicit formula for every $k>0$. These averages allow
cancellation between different $n$. In \eqref{intro-main} we square
each error before summing, which leads via Bessel's inequality to a
fourth moment on the circle.

\subsection{Exceptional sets}
Let $E(X)$ count the exceptions in Corollary~\ref{intro-exceptions}.
The unconditional estimate $E(X)=o(X)$ goes back to Tchudakoff,
van der Corput and Estermann \cite{Tch1938,Corput1938,Est1938}.
Vaughan \cite{Vau1972} proved $E(X)\ll X\exp(-c\sqrt{\log X})$ for
some $c>0$, allowing a correction in the mean square for a possible
exceptional real zero. Montgomery and Vaughan \cite{MV1975} obtained
$E(X)\ll X^{1-\delta}$ for some absolute $\delta>0$, and
Li \cite{Li2000} obtained the exponent $0.914$. Bhowmik and
Grimmelt \cite{BG2026} survey the role of the major arcs in bounding
the exceptional set and give an explicit formula for their contribution.

One can also ask how the exceptions are distributed within a dyadic
interval. For $H=X^\theta$ with $0<\theta<1$ fixed, Perelli and
Pintz \cite{PP1993} obtained $E(X+H)-E(X)=o(H)$ for $\theta>7/36$.
Mikawa \cite{Mik1992} used sieve methods to reach $\theta>7/48$,
and Jia \cite{Jia1996} proved the estimate for $\theta>7/108$.
For longer intervals Languasco \cite{Lang2004} obtained a power saving
in $H$ when $H\ge X^{7/24+7\delta}$ for a suitable $\delta>0$.

Under Dirichlet GRH, Corollary~\ref{intro-exceptions} gives $o(H)$
by direct comparison when $\theta>3/8$. The mean square also detects
large errors at integers that do have representations. For any $H>0$ we obtain
\[
 \#\{X<n\le 2X: |R(n)-n\mathfrak S(n)|>H\}
 \ll_\varepsilon X^{19/8+\varepsilon}H^{-2},
\]
since each such $n$ contributes at least $H^2$ to \eqref{intro-main}.
For example, taking $H=X^{3/4}$ gives $O_\varepsilon(X^{7/8+\varepsilon})$
deviations in either direction.

Li and Liu \cite{LiLiu} study a fourth moment on minor arcs for
sums and differences of primes under a zero-free half-plane
hypothesis. In a preprint on the Linnik--Goldbach problem,
Aquila \cite{AquilaFour} derives a minor-arc fourth moment of order
$N^{12/5+\varepsilon}$ for a damped sum using the conditional
comparison estimate specified there in equation~(2.1). Our fourth
moment concerns the full circle after subtraction of a local
approximation.

Using the result of Alp\"oge on Dirichlet zeros cited there, Droll
\cite[Theorems 1.1 and 1.3]{Droll} gives the exponents
$29/225+\varepsilon$ for exceptions and $83/641+\varepsilon$ for
even integers with fewer than $n/(768000\log^2 n)$ ordered prime
pairs in a dyadic interval. See also Wang \cite{Wang}.
Under Dirichlet GRH, Alpha Squared Labs \cite{AlphaSquared} gives $69/200+\varepsilon$
for even integers whose logarithmically weighted prime-pair count
falls below $49/100$ of the predicted main term. These estimates
improve on the exponent in Corollary~\ref{intro-exceptions}, which
we include only as a consequence of \eqref{intro-main}.

The distinction also concerns the mean square used in the proof.
In the $69/200$ argument of \cite{AlphaSquared}, write $F$ for the
damped Mangoldt sum, $T$ for the signed comparison sum, $U$ for
the cross term and $M$ for their combined major-arc reference.
The squared $L^2$ norm bounded at exponent $469/200+\varepsilon$
is that of $F^2-(T^2+2U)-M$. To obtain \eqref{intro-main} by this
route one would also need to control the Fourier coefficients of
$T^2+2U+M$ relative to the damped singular-series prediction.

\subsection{Structure of the proof}
The argument takes place on the circle at scale $Y=4X_0$.
On each Farey cell of order $Q=\lfloor\sqrt{Y}\rfloor$ we subtract
the local Ramanujan approximation from a smooth prime sum. If $D$
denotes the resulting discrepancy, our main task is to prove
\begin{equation}\label{intro-fourth}
             \int_{\T}|D(\theta)|^4\,d\theta\ll_\varepsilon Q^{19/4+\varepsilon}.
\end{equation}
The error from squaring $D$ has precisely this cost by Bessel's
inequality. The other terms, including the error in replacing the
Farey model by the singular series, cost $O_\varepsilon(Y^{2+\varepsilon})$
in squared norm.

A large value of the original sum can be tested near fractions of
many different denominators. The estimate in Lemma~\ref{a-grid}
controls all the residues of each such denominator, including residues
with a common factor with it. We use this information on a single set
of separated large values. We then expand the prime weights by
Heath-Brown's identity \cite{HB} inside a linear pairing with this set.
A bilinear estimate and a restriction on the possible lengths of
subproducts leave five groups. Extracting a prime variable produces
samples of one complementary polynomial at dilates of the large values.

The two pairs of prime labels in a rectangle of four observations
may exchange roles. The exchange lets us bound the size of a graph
and its average degree using the same incidence counts. At each
vertex we lift two of the original observations to a single angle
by the Chinese remainder theorem. When many paths connect two
vertices, the prime products on the paths lie in a plane in a
three-dimensional lattice. The plane supplies a common denominator.
Coprimality puts each middle vertex on the same rational grid as
the endpoints. We finish by counting paths in two directions on
each grid and by bounding the number of grids that contain a given
edge.

\subsection{Conventions}
We write $e(t)=\exp(2\pi i t)$, $\T=\R/\Z$, and
$\|t\|$ for the distance to the nearest integer. All integrals on
$\T$ use probability measure. The notation $n\sim M$ denotes a
dyadic interval of scale $M$, with harmless changes at endpoints.
Bombieri \cite{Bombieri1965} related the large sieve to the estimation
of a singular series in the circle method. Davenport and Halberstam
\cite{DH1966} studied the mean square of a trigonometric polynomial
at separated points. We use the following dual form of the large sieve
\cite{MV}. For points $\theta_j$ at mutual distance at least $\delta$
and an interval $I$ of integers of length $L$ it gives
\[
 \sum_{n\in I}\left|\sum_j b_j e(n\theta_j)\right|^2
       \ll (L+\delta^{-1})\sum_j|b_j|^2 .
\]

By duality we also use
\[
 \sum_j\left|\sum_{n\in I} a_n e(n\theta_j)\right|^2
       \ll (L+\delta^{-1})\sum_{n\in I}|a_n|^2 .
\]
Outside the contradiction argument, $A\lsim B$ means that
$A\ll_\eta Q^\eta B$ for every $\eta>0$, uniformly in the indicated
ranges. In a proof by contradiction we let $Q$ tend to infinity along a
sequence witnessing a fixed excess in the exponent in
\eqref{intro-fourth}. We may pass to subsequences on which the
boundedly many logarithms of scales to base $Q$ have limits.
The notation $A\lsim B$ means $A\le Q^{o(1)}B$ along this sequence,
and $A\gtrsim B$ denotes the reverse bound with the same convention.
Subpower factors, including a fixed power of the divisor function
on integers of polynomial size, are absorbed in these bounds.
Whenever we use a strict inequality between limiting exponents,
the gap dominates all such losses. We only take limits of lengths
and counts after the corresponding finite choices have been made.

%% file: src/grid.tex
\section{The additive grids and the large values of the prime sum}
\label{a-section}

Put \(Y=4X_0\) and \(Q=\lfloor\sqrt Y\rfloor\).
Fix a smooth nonincreasing function
\(\psi\) on \([0,\infty)\) equal to one on \([0,1/2]\) and zero on
\([1,\infty)\). Our sums are
\[
 S(\theta)=\sum_{n\ge1}\Lambda(n)\psi(n/Y)\e(n\theta),\qquad
 T(\theta)=\sum_{n\ge1}\psi(n/Y)\e(n\theta).
\]
For \(U_h=(\Z/h\Z)^\times\) and \(c_h(b)=\sum_{a\in U_h}\e(ab/h)\) set
\[
 D_{h,b}(\beta)=S(b/h+\beta)-\frac{c_h(b)}{\varphi(h)}T(\beta).
\]
We will use the same observations of \(S\) on many grids. It is
important that the estimate include all residues \(b\), even zero.

\subsection{A local mean square under Dirichlet GRH}

At modulus one the discrepancy in Lemma~\ref{a-grid} is a smoothly
weighted exponential sum with coefficients $\Lambda(n)-1$. For a sharp cutoff,
Languasco and Perelli \cite{LP2000} proved under RH that, in suitable
ranges, asymptotic formulae for its local mean square, the Selberg
integral and the pair correlation of zeta zeros are equivalent.
Languasco, Perelli and Zaccagnini \cite{LPZ2012} quantified the link
between pair correlation and the Selberg integral. Languasco and
Zaccagnini \cite{LZ2014} related error terms for that integral to
those for the local mean square.
For the variant of the Selberg integral involving $\pi(x)$,
Zaccagnini \cite{Zac1998} obtained an unconditional estimate for
intervals as short as $x^{1/6-o(1)}$.

For general moduli, additive Parseval leads to linear exponential
sums in progressions. Balog and Perelli \cite{BP1985} estimated such
sums in a single progression near rational frequencies.
Matom\"aki \cite{Mat2009} averaged over moduli with well-factorable
weights. Our grid estimate keeps the modulus fixed and sums over
all numerators. On the progression side the sum over reduced
classes parallels the total short-interval variance studied by
Goldston and Y{\i}ld{\i}r{\i}m \cite{GYsum1998}. They also proved a
GRH lower bound for the variance in one class \cite{GYone2001}.

Pointwise results under GRH include explicit error bounds for
$\sum_{n\le x}\Lambda(n)\chi(n)$ \cite{EHP2022} and explicit intervals
containing a prime in a prescribed reduced class \cite{DGM2019}.
Bennett, Martin, O'Bryant and Rechnitzer \cite{BMOR2021} give explicit
bounds for the number of zeros of a Dirichlet $L$-function up to
height $T$. We prove the grid estimate directly under Dirichlet GRH,
using Jensen's formula to count zeros in unit intervals and Plancherel
to control their combined contribution.

\begin{lemma}\label{a-grid}
Assume Dirichlet GRH. For \(Y\ge 3\), \(1\le h\le Y\) integral and
\(1/Y\le\Delta\le1/8\),
\[
 \sum_{b\bmod h}\int_{-\Delta}^{\Delta}
 \left(|D_{h,b}(\beta)|^2+Y^{-2}|D'_{h,b}(\beta)|^2\right)d\beta
 \ll_\psi hY\Delta\log^2(3Y).
\]
\end{lemma}

\begin{proof}
We treat \(w(x)=\psi(x)\) and \(w(x)=2\pi i x\psi(x)\) together.
The second weight differentiates both sums with respect to \(\beta\)
and divides by \(Y\). Write
\[
 T_w=\sum_{n\ge1}w(n/Y)\e(n\beta),\qquad
 B_a=\sum_{\substack{n\ge1\\n\equiv a\bmod h}}
       \Lambda(n)w(n/Y)\e(n\beta).
\]
Additive Parseval gives the sum of squares over \(b\) as
\[
 h\sum_{a\notin U_h}|B_a|^2+
 h\sum_{a\in U_h}|B_a-T_w/\varphi(h)|^2 ,
\]
with \(a\) ranging over residue classes. The first sum including its
factor \(h\) is \(O(h\log^4(3Y))\), since the only contributing
integers are powers of primes dividing \(h\), of total Mangoldt
weight at most \(\sum_{p\mid h}\log Y\). By character orthogonality
the second sum including \(h\) equals \(h/\varphi(h)\) times
\(\sum_{\chi\bmod h}|E_\chi(\beta)|^2\), where
\[
 E_\chi(\beta)=\sum_{n\ge1}\Lambda(n)\chi(n)w(n/Y)\e(n\beta)
                   -\delta_\chi T_w
\]
and \(\delta_\chi\) is one for the principal character and zero
otherwise. After integration the nonunit term contributes
\(O(2\Delta h\log^4(3Y))\ll hY\Delta\log^2(3Y)\).
It therefore suffices to prove uniformly in \(\chi\) that
\begin{equation}\label{a-character}
 \int_{-\Delta}^{\Delta}|E_\chi(\beta)|^2\,d\beta
          \ll_\psi Y\Delta\log^2(3Y).
\end{equation}

\emph{Zeros and the contour.}
Write \(L(s)=L(s,\chi)\). We record the bounds needed to move a
Mellin integral. In \(\Re s>0\) the extra Euler factors of an induced
character have no zeros. All zeros there have real part \(1/2\), by
GRH in the open strip, the Euler product to its right and the
classical nonvanishing on \(\Re s=1\). For the theory of Dirichlet
characters and the nonvanishing argument see Davenport
\cite{Davenport} and Montgomery and Vaughan \cite{MVBook}.
For completeness, at
\(\sigma>1\) the Euler products give
\[
 \zeta(\sigma)^3|L(\sigma+it,\chi)|^4
                    |L(\sigma+2it,\chi^2)|\ge1
\]
by \(3+4\cos x+\cos(2x)\ge0\). A zero at \(1+it\) is thus
impossible unless \(t=0\) and \(\chi\) is real. For real
nonprincipal \(\chi\), a zero at 1 would make \(\zeta(s)L(s,\chi)\)
holomorphic in \(\Re s>0\). Its Dirichlet coefficients are nonnegative
and at least one on all squares, by the Euler factors. Expanding at 2
and evaluating the Taylor series at \(1/2\) would give convergence
of its Dirichlet series there, by interchanging nonnegative sums
in the expansion of \(n^{-2}\exp((3/2)\log n)\). This contradicts the
contribution of the squares. The principal character gives a simple
pole at 1.

Set \(s_0=2+it\), \(\ell(t)=\log(3h(2+|t|))\) and
\(F(s)=((s-1)/(s+1))^{\delta_\chi}L(s)\).
On \(|s-s_0|\le31/16\) we have \(|F(s)|\ll h(2+|t|)\).
For a nonprincipal character this follows from partial summation
and the bound \(h\) for its partial sums. For a principal character
use
\[
 \zeta(s)=\frac{s}{s-1}-s\int_1^\infty (x-\lfloor x\rfloor)x^{-s-1}\,dx
\]
and bound the omitted Euler factors together by \(2^{\#\{p:p\mid h\}}\le h\).
Also \(|F(s_0)|\gg1\) by absolute convergence of the Euler product.
Here and below \(\rho\) denotes a zero of \(L(s,\chi)\) in the open
critical strip, counted with multiplicity.
Jensen's formula bounds the number of zeros in \(|s-s_0|\le15/8\)
by \(O(\ell(t))\), with multiplicities. This includes every zero
\(\rho=1/2+i\gamma\) with \(|\gamma-t|\le1\).
Divide \(F\) by the product of \(s-\rho\) over the zeros in this
smaller disk. The quotient \(F_0\) has modulus at most \(\exp(O(\ell(t)))\)
throughout the larger disk, by the maximum principle and the gap
\(1/16\) between the radii. Its modulus at the center is at least
\(\exp(-O(\ell(t)))\). Apply Borel--Carath\'eodory to the branch of
\(\log(F_0(s)/F_0(s_0))\) vanishing at \(s_0\), which is analytic
in the smaller disk. This bounds the logarithm by \(O(\ell(t))\)
up to radius \(29/16\). Cauchy's estimate gives
\[
 \frac{F'}F(s)=\sum_{|\rho-s_0|\le15/8}\frac1{s-\rho}
                         +O(\ell(t))\qquad (|s-s_0|\le7/4)
\]
away from zeros. On the line \(\Re s=1/4\), the horizontal distance
to every zero in the sum is \(1/4\), and
\(F'/F-L'/L=\delta_\chi((s-1)^{-1}-(s+1)^{-1})\) is bounded.
It follows that
\begin{equation}\label{a-log-derivative}
 \left|\frac{L'}L(1/4+it)\right|\ll\ell(t).
\end{equation}
In each unit interval at large positive or negative height one can
choose \(t\) at distance \(\gg1/\ell(t)\) from every such zero ordinate,
by the same count on a bounded enlargement. There
\(L'/L(\sigma+it)\ll\ell(t)^2\) for \(1/4\le\sigma\le2\).

\emph{A smooth dyadic block.}
Choose a smooth cutoff \(\omega\) equal to one up to \(5/4\)
and zero from \(7/4\) onwards. For \(K=1,2,4,\ldots\) up to
\(2Y\), use the weight \(W(n/K)\) where
\[
 W(x)=(\omega(x)-\omega(2x))w(Kx/Y).
\]
The weights telescope to \(w(n/Y)\) for \(n\ge1\), and
\(W\) is supported inside \((1/2,2)\).
All its derivatives are bounded uniformly. Put \(u=K\beta\) and
\[
 P(s,u)=\int_0^\infty W(x)x^{s-1}\e(ux)\,dx .
\]
For \(1/4\le\sigma\le2\), repeated integration by parts in \(\log x\)
gives, for each \(A>0\),
\begin{equation}\label{a-mellin-tail}
 |P(\sigma+it,u)|\ll_A (1+|t|)^{-A}
                 \qquad (|t|\ge 100(1+|u|)).
\end{equation}
Indeed the phase derivative is \(t+2\pi ux\), bounded away from
zero by a fixed multiple of \(|t|\), and the higher derivatives are
\(O(|t|)\).

By Mellin inversion on \(\Re s=2\) against \(-L'/L\), followed by
the shift to \(1/4\), the contribution of this block to \(E_\chi\)
is
\begin{equation}\label{a-explicit}
 -\sum_\rho K^\rho P(\rho,u)
 +\frac1{2\pi}\int_\R
     \left(-\frac{L'}L\right)(1/4+it)
     K^{1/4+it}P(1/4+it,u)\,dt
 +O(1).
\end{equation}
The error is uniform in \(K,\beta,\chi\) and vanishes for a
nonprincipal character. The horizontal integrals tend to zero by
\eqref{a-mellin-tail} at the chosen heights. Zeros count with multiplicity.
The pole term \(\delta_\chi K P(1,u)\) cancels the continuous
main term. Indeed Poisson summation gives
\(\sum_n W(n/K)\e(n\beta)=KP(1,u)+O(1)\) for \(|\beta|\le1/8\),
as the other frequencies contribute
\(O_A(K\sum_{m\ne0}(1+K|m-\beta|)^{-A})\) for \(A>1\).

\emph{Mean square of the zero sum and the integral.}
For either term of \eqref{a-explicit}, factor out \(K^\sigma\),
with \(\sigma=1/2\) or \(1/4\). The remaining expression has the form
\(\int P(\sigma+it,u)\,d\eta(t)\), with a locally finite complex measure whose
total variation on \([t,t+1]\) is \(O(\ell(t))\). This follows
from the zero count or \eqref{a-log-derivative}, since
\(|K^{it}|=1\). Write \(L_0=K\Delta\). For \(|u|\le L_0\) the part
\(|t|>100(1+L_0)\) is \(O(\log(3Y))\) by \eqref{a-mellin-tail}.
If \(L_0\le1\) the remaining part has this same pointwise bound.

For \(L_0>1\), restrict the measure to \(|t|\le100(1+L_0)\) and
denote it by \(\eta_0\). Plancherel in \(u\) gives
\[
 \int_\R\left|\int P(\sigma+it,u)\,d\eta_0(t)\right|^2 du
 =\int_0^\infty |W(x)|^2x^{2\sigma-2}
       \left|\int x^{it}\,d\eta_0(t)\right|^2dx .
\]
After expansion the kernel in \(t,t'\) is
\(O((1+|t-t'|)^{-2})\), by two integrations by parts in \(\log x\).
Each unit interval has mass in total variation \(O(\log(3Y))\)
and there are \(O(L_0)\) such intervals. Summing the kernel gives
\(O(L_0\log^2(3Y))\). Thus in both ranges, on returning to
\(\beta=u/K\), the integral of the squared modulus of the block on
\([-\Delta,\Delta]\) is
\[
 \ll (K+K^{1/2})K^{-1}L_0\log^2(3Y)+\Delta
 \ll K\Delta\log^2(3Y).
\]
The triangle inequality in \(L^2\) and
\(\sum_{K\ {\rm dyadic},\,K\le2Y}\sqrt K\ll\sqrt Y\)
give \eqref{a-character}, proving the lemma.
\end{proof}

\begin{remark}
The Lean theorem
\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/6241919f42bb85abcb75fcff7162e8ef462778fc/lean/Conjectures/Goldbach/KcDeviationGridMeanSquare/Lemma5Grid.lean}{\texttt{KcDeviation.lemma5\_additive\_grid\_l2}}
assumes Dirichlet GRH, uses \(\exp(-n/Y)\), and subtracts
\((c_h(b)/\varphi(h))(Y^{-1}-2\pi i\beta)^{-1}\). It covers
\(0<\Delta\le2\) and contains no derivative term.

To see how this estimate would also yield Lemma~\ref{a-grid}, write
each of our two weights as \(\exp(-x)f(x)\) on the positive half-line,
where \(f\) is smooth of compact
support on \(\R\). Fourier inversion of \(f\) shifts \(\beta\)
to \(u=\beta+s/Y\). For \(|s|\le Y/4\) we have \(|u|\le3/8\), so
\[
 (\exp(Y^{-1}-2\pi i u)-1)^{-1}=(Y^{-1}-2\pi i u)^{-1}+O(1).
\]
As \(|c_h(b)|\le\varphi(h)\), replacing the polar term by the geometric
series costs \(O(h\Delta)\) in the summed squared norm on the original
interval. Apply the exponential estimate at radius
\(\Delta+|s|/Y\le \Delta(1+|s|)\), then Minkowski's inequality against
the rapidly decreasing Fourier transform of \(f\). For \(|s|>Y/4\)
the trivial bounds for both exponential series suffice by rapid decay.
This argument treats the derivative through its own weight.
The formal proof uses Abel summation instead of this Fourier change
of weight and does not require Lemma~\ref{a-grid} in its displayed form.
\end{remark}

\subsection{Farey cells and the discrepancy}

We use a Farey dissection as in the classical circle method
\cite{VaughanBook}. Take the reduced fractions \(c/q\) of order \(Q\) on the circle,
including \(0/1\) once. Partition the circle into half-open cells by
the mediants of consecutive fractions, with periodic continuation.
The side of the cell of \(c/q\) facing a neighbor of denominator \(q'\)
has length
\begin{equation}\label{a-width}
 \frac1{q(q+q')}\in
 \left[\frac1{2qQ},\frac1{q\sqrt Y}\right]
\end{equation}
by the Farey neighbor identities, since \(Q+1\le q+q'\le2Q\).
For \(\theta=c/q+\beta\) in this cell define
\[
 M_0(\theta)=\frac{\mu(q)}{\varphi(q)}T(\beta),\qquad
 D(\theta)=S(\theta)-M_0(\theta)=D_{q,c}(\beta).
\]
Indeed, if \(b/h=d/k\) in lowest terms, then
\begin{equation}\label{a-reduce}
 \frac{c_h(b)}{\varphi(h)}=\frac{c_k(d)}{\varphi(k)}
                          =\frac{\mu(k)}{\varphi(k)} .
\end{equation}
The reduction \(U_h\to U_k\) is onto with equal fibers by the Chinese
remainder theorem. In \(c_k(d)\) insert
\(\mathbf 1_{(a,k)=1}=\sum_{m\mid(a,k)}\mu(m)\). The sum over
multiples of \(m\) vanishes unless \(k/m\mid d\), leaving \(m=k\).
This includes \(k=1\).

We allow constants to depend on \(\psi\) and take \(Y\) sufficiently
large. For a continuously differentiable \(f\) on an interval \(I\) of length \(1/Y\)
and \(\beta\in I\), the fundamental theorem of calculus and
Cauchy--Schwarz give
\begin{equation}\label{a-sobolev}
 |f(\beta)|^2\ll Y\int_I (|f|^2+|f'/Y|^2).
\end{equation}
This local integration argument also occurs in Gallagher's proof
of the large sieve \cite{Gallagher1967}. Apply Lemma~\ref{a-grid} with
\(\Delta=1/(q\sqrt Y)+1/Y\) for \(q\le Q\). The sum over \(c\in U_q\)
of these integrals for \(D_{q,c}\) on the entire enlarged interval
is \(\lsim Q\). Thus on the cells of a single denominator the
integral of \(|D|^2\) is \(\lsim Q\), and \(|D|^2\lsim Q^3\)
pointwise by \eqref{a-sobolev}. This uses the smooth local functions
on the enlarged intervals, so no differentiation of a partition is
involved. We obtain
\begin{equation}\label{a-low}
 \int_{\T}|D|^2\lsim Q^2,\qquad
 \int_{\{q\le Q^{7/10}\}}|D|^4\lsim Q^{47/10},\qquad
 \int_{\{|D|\le Q^{11/8}\}}|D|^4\lsim Q^{19/4},
\end{equation}
where \(q\) denotes the denominator of the cell containing the
point of integration.

\subsection{The original observations}
\label{a-observations}

Suppose that for some fixed \(\delta>0\) and a sequence \(Y\to\infty\)
we have
\(\int_\T |D|^4\ge Q^{19/4+\delta}\).
By \eqref{a-low} we can select a level \(V\le |D|<2V\) above
\(Q^{11/8}\) and a single dyadic range of \(q>Q^{7/10}\) whose
intersection contributes at least \(Q^{19/4+\delta-o(1)}\).
There are only \(O(\log^2 Q)\) choices by the pointwise bound.
Let \(\Theta\) be a maximal \(1/Y\)-separated subset of this
intersection and \(N=|\Theta|\). Its intervals of radius \(1/Y\)
cover the intersection, so
\begin{equation}\label{a-excess}
 Q^{19/4+\delta-o(1)}\ll NV^4/Y .
\end{equation}
Passing to a subsequence, take limiting exponents
\[
\begin{gathered}
 V=Q^{3/2-v+o(1)},\qquad q=Q^{r+o(1)},\qquad N=Q^{\nu-u+o(1)},\\
 \nu=1+2v,\qquad g=1-2v,\qquad w=2v-1/5 .
\end{gathered}
\]
These exist after extraction since all three quantities are bounded
above and below by fixed powers of \(Q\). We have \(0\le v\le1/8\)
and \(7/10\le r\le1\).

Define
\[
 \mathcal H_Y(\theta)=\min_{h\in\N,\,h\ge1}
                         (h+Y\norm{h\theta}).
\]
Dirichlet approximation gives \(\mathcal H_Y(\theta)\ll Q\).
On a cell of denominator \(q\) we also have
\(\mathcal H_Y(\theta)\ge q/2\). Indeed for \(h<q/2\),
\(\norm{h\theta}\ge 1/q-h/(q\sqrt Y)\ge1/(2q)\) by
\eqref{a-width}. Abel summation of the geometric progression gives
\begin{equation}\label{a-geometric}
 |T(\beta)|\ll \frac{Y}{1+Y\norm{\beta}}.
\end{equation}
For every \(1\le h\le Y\), reduce \(b/h=d/k\) as in
\eqref{a-reduce}. Since \(k/\varphi(k)\le2^{\omega(k)}\le\tau(k)\lsim1\)
and \(\norm{k\theta}\le k\norm{\theta-d/k}\), at every
\(\theta\in\Theta\) we have
\[
 \left|\frac{c_h(b)}{\varphi(h)}T(\theta-b/h)\right|
 \lsim \frac{Y}{k+Y\norm{k\theta}}
 \le \frac{Y}{\mathcal H_Y(\theta)}\ll Q^{13/10}.
\]
This is \(o(V)\) and includes the model on the original cell.
Consequently \(|S(\theta)|\asymp V\) and
\(|D_{h,b}(\theta-b/h)|\asymp V\) simultaneously on all these grids.

For integers \(j\) and real \(J\) with \(1\le j\le J\le Q^{17/10}\), we claim
\begin{equation}\label{a-fold}
 \#\{\theta\in\Theta:\norm{j\theta}\le J/Y\}
                          \lsim JQ^{-g}.
\end{equation}
Both cutoffs \(j\le J\) and \(\norm{j\theta}\le J/Y\) may be enlarged
by subpower factors, as may the upper bound on \(J\). Indeed it
suffices to replace \(J\) by the enlarged parameter throughout.
For each counted point choose the nearest integer to \(j\theta\),
with residue \(b\bmod j\), and take the signed displacement
\(\beta\) from \(b/j\), of size at most \(J/(jY)\). Apply
\eqref{a-sobolev} to \(D_{j,b}\) on intervals centered at these
displacements. For each \(b\) the interiors are disjoint by circular
separation. All intervals lie in \([-\Delta,\Delta]\) for
\(\Delta=J/(jY)+1/Y\), which lies in the range of Lemma~\ref{a-grid}.
That lemma includes all residues in a single sum. It bounds the count
times \(V^2\) by \(O(Y\cdot jY\Delta\log^2(3Y))\).
Here \(jY\Delta=J+j\le 2J\), so division by \(V^2\) proves \eqref{a-fold}.

Taking \(j\) to attain the minimum and \(J=\mathcal H_Y(\theta)\)
gives \(Q^g\lsim\mathcal H_Y(\theta)\) for every observation.
For a fixed original denominator \(q\), take \(j=q\) and
\(J=\sqrt Y\) in \eqref{a-fold}, using \eqref{a-width}.
Thus the number \(N_q\) of observations at \(q\) satisfies
\(N_q\lsim Q^{2v}\). At a given reduced \(c/q\), separation also
gives the bound \(O(1+\sqrt Y/q)=O(Q/q)\).
Summing \(N_q\) over the chosen dyadic range yields
\(\nu-u\le r+2v\). Together with \eqref{a-excess} this proves
\[
 1-u\le r\le1,\qquad u\ge0,\qquad
 19/4+\delta\le 5-u-2v=24/5-u-w .
\]
Thus \(u+2v\le1/4-\delta\), \(v<1/8\) and \(u+w\le1/20-\delta\). The same
fixed \(\delta\) will be used in the final path count.
All of these constraints hold on the same set \(\Theta\).

%% file: src/grouping.tex
\section{A bilinear estimate and five groups of factors}
\label{b-section}

We keep the observations $\Theta$ with their original separation,
denominator range and height $V$. Set
\[
 \rho_\theta=\overline{S(\theta)}/|S(\theta)|,\qquad
 \mathcal A(F)=\sum_{\theta\in\Theta}\rho_\theta F(\theta).
\]
Thus $\mathcal A(S)\asymp NV$. By \eqref{a-excess} the limiting
exponent of $NV^4/Y$ satisfies
\begin{equation}\label{b-level}
 E=\nu-u+4-4v=5-u-2v>19/4,
\end{equation}
so $u+2v<1/4$. Only the pairing $\mathcal A(S)$ will be expanded.
In particular, the estimates for $\Theta$ will always come from
the original prime sum.

\subsection{Selecting a product}

Let $\mathbf 1$ be the constant arithmetic function of value one and
$\delta_1$ the identity for Dirichlet convolution. Put
$\mu_0(n)=\mu(n)\mathbf 1_{n\le Q^{1/16}}$. For $n\le Y$ we have
the Heath-Brown identity
\[
 \Lambda(n)=\sum_{j=1}^{40}(-1)^{j-1}\binom{40}{j}
  \bigl(\mu_0^{*j}*\mathbf 1^{*(j-1)}*\log\bigr)(n).
\]
Indeed $\delta_1-\mu_0*\mathbf 1$ is supported on $n>Q^{1/16}$,
so its fortieth convolution power is supported on $n>Q^{5/2}>Y$
for large $Q$. Expand this power, convolve with $\Lambda$ and use
$\mathbf 1*\Lambda=\log$.

Split the variables into dyadic intervals, retaining the weight
$\psi(n/Y)$ at their product $n$. There are $O((1+\log Q)^{80})$
terms with nonempty support. The triangle inequality selects one
such sum
\[
 F(\theta)=\sum_{n_i\in [W_i,2W_i)}
  \left(\prod_{i=1}^{2j}a_i(n_i)\right)\psi(n/Y)\e(n\theta),
 \qquad n=\prod_{i=1}^{2j}n_i,
\]
with $a_i\in\{\mu_0,\mathbf 1,\log\}$ satisfying
\begin{equation}\label{b-large}
 NV\lsim |\mathcal A(F)|.
\end{equation}
Call each individual variable an atom. Put $X=\prod_i W_i$.
Then $X\le Y$ and every tuple in the box has product $\asymp X$.
Passing to a subsequence, fix $j$ and the types of the atoms, write
$X=Q^{2-c_0+o(1)}$ with $c_0\ge0$, and take limits of the exponents
of all the lengths. Here $c_0$ denotes the loss in the product
length, distinct from the prime exponent $a$ in the next section.
Each coefficient of $F$ is bounded by $Q^{o(1)}$
by the divisor bound. For background on divisor estimates and
bilinear forms with arithmetic coefficients see Iwaniec and Kowalski
\cite{IK}. The additive large sieve at separation
$\gg 1/Y$ gives
\[
 \sum_{\theta\in\Theta}|F(\theta)|^2\lsim (Y+X)X\ll YX.
\]
Consequently $NV^2\lsim YX$ by Cauchy--Schwarz and
\eqref{b-large}, which gives
\begin{equation}\label{b-short}
 0\le c_0\le u.
\end{equation}

For an account of lattice point bounds in terms of successive minima
see Betke, Henk and Wills \cite{BHW1993}. In the full-rank case we
use the following volume estimate, also needed for the path count.

\begin{lemma}\label{b-volume}
Let $\Gamma$ be a lattice in $\R^j$ and $\mathcal B$ a box centered
at the origin. If $\Gamma\cap\mathcal B$ spans $\R^j$, then
\[
 \#(\Gamma\cap\mathcal B)\le
 (j+1)^j\operatorname{vol}(\mathcal B)/\operatorname{covol}(\Gamma).
\]
\end{lemma}

\begin{proof}
Choose $j$ independent points in $\Gamma\cap\mathcal B$ and let
$\Gamma_0$ be the sublattice they generate. Within each coset of
$\Gamma_0$, translate their half-open fundamental parallelepiped by
the counted points of that coset. The translates are disjoint and
lie in $(j+1)\mathcal B$. Sum this bound over the
$\operatorname{covol}(\Gamma_0)/\operatorname{covol}(\Gamma)$ cosets.
\end{proof}

For an atom of weight $1$ or $\log$ and length $W=Q^{t+o(1)}$,
sum over this variable first, before any separation of $\psi$.
The supremum and total variation of its weight including $\psi$
are $O(\log(3Y))$ uniformly in the other variables.
Abel summation and the geometric
sum bound give, with $L=X/W$,
\begin{equation}\label{b-flat}
 |F(\theta)|\lsim
 \sum_{m\asymp L}\min(W,\norm{m\theta}^{-1})
 \lsim L+\frac{Y}{\mathcal H_Y(\theta)} .
\end{equation}
Here $\norm{m\theta}^{-1}$ is read as infinity at an integer.
For the second inequality count $m$ with $\norm{m\theta}\le s$
at widths $s=2^j/W$, from $j=0$ until $s\ge1$. Each summand is
at most twice the reciprocal of the first qualifying width. The lattice
$(m,m\theta-h)$, $m,h\in\Z$, has covolume one. In the box of radii
$O(L),O(s)$ the full rank count is $O(Ls)$ by Lemma~\ref{b-volume}.
On one line with
nonzero first coordinate each nonzero point has
$|m|+Y|m\theta-h|\ge\mathcal H_Y(\theta)$, so the number of
nonzero multiples of a generator in the box is
$O((L+Ys)/\mathcal H_Y(\theta))$. A vertical line contributes no
admissible $m$. Divide the counts by $s$ and use $L/s\le X\le Y$.

The lower bound $\mathcal H_Y(\theta)\ge Q^{1-2v-o(1)}$ on
$\Theta$ makes the second term in \eqref{b-flat} negligible compared
with $V$, since $1+2v<3/2-v$. It follows from \eqref{b-large} that
\begin{equation}\label{b-length}
 t\le 1/2+v-c_0 .
\end{equation}
The remaining atoms have weight $\mu_0$ and exponents at most $1/16$.

\subsection{Collisions of two observations}

Two counts on the original set control the collisions.
For positive integral $z$ and $0<U\le Q^{1/3}$, with any fixed constants in the
size restrictions, we have
\begin{equation}\label{b-count}
 \begin{aligned}
 \#\{\phi\in\Theta\mid \norm{z\phi}\ll U/Q\}
   &\lsim Q^{2v}U &&(1\le z\ll QU),\\
 \#\{1\le z\ll QU\mid \norm{z\theta}\ll U/Q\}
   &\lsim U^2+Q^{2v}U &&(\theta\in\Theta).
 \end{aligned}
\end{equation}
For the first apply \eqref{a-fold} with $J=CQU$. A sufficiently
large fixed $C$ ensures $J\ge1$ if the range of $z$ is nonempty,
and $J\ll Q^{4/3}$ lies within the permitted range. For the
second, use the determinant-one lattice
$(z/Q,Q(z\theta-h))$ in a box of radii $O(U)$. In rank two the
area bound suffices. In rank one its generator has length at least
$Q^{-2v-o(1)}$ by the bound for $\mathcal H_Y$, or by the vertical
spacing if $z=0$. The origin is excluded in this count.

The next lemma relates small linear forms in two angles to simultaneous
rational approximation. This relation is the subject of Mahler's
transference principle \cite{Mahler1939} and of bounds for boxes due to
Banaszczyk \cite{Banaszczyk1995}. We construct the denominator directly,
according to the rank of the lattice points in the box.

\begin{lemma}\label{b-pair}
Suppose $HZ\asymp X$, $H=Q^{p+o(1)}$ and $p<1+c_0-2v$. Let
\[
 G(\theta)=\sum_{s\asymp H}\sum_{m\asymp Z}
              \alpha_s\beta_m \e(sm\theta),\qquad
 |\alpha_s|,|\beta_m|\lsim 1,
\]
with coefficients common to all observations.
If $NV\lsim|\mathcal A(G)|$, then
\begin{equation}\label{b-bilinear}
 N\lsim Q^{1-(p+c_0)/2+4v}+Q^{1-p-c_0+6v}+Q^{8v-2c_0}.
\end{equation}
\end{lemma}

\begin{proof}
The exponent $2-c_0-p$ of $Z$ exceeds $1-2c_0+2v>0$.
Apply Cauchy--Schwarz in $m$, using $\sum|\beta_m|^2\lsim Z$.
For any nonnegative Schwartz function $\Phi$ with
$\Phi(m/Z)\ge1$ on the support of $\beta_m$, we get
\[
 N^2V^2\lsim Z\sum_{m\in\Z}\Phi(m/Z)
 \left|\sum_{\theta\in\Theta}\rho_\theta
                 \sum_{s\asymp H}\alpha_s\e(sm\theta)\right|^2.
\]
For compact Fourier support take $\Phi(x)=4|f(\eta x)|^2$, where
$f$ is Schwartz with compact Fourier support and $f(0)=1$,
and $\eta>0$ is a sufficiently small fixed constant. By Poisson
summation,
\[
 \left|\sum_{m\in\Z}\Phi(m/Z)\e(mx)\right|
   = Z\left|\sum_{k\in\Z}\widehat\Phi(Z(k-x))\right|
   \ll Z\mathbf 1_{\norm{x}\le C/Z}.
\]
Expanding the squares therefore gives
\begin{equation}\label{b-poisson}
 N^2V^2\lsim Z^2\sum_{\theta,\phi\in\Theta}
 \#\{s,t\asymp H\mid \norm{s\theta-t\phi}\le C/Z\}.
\end{equation}

For each pair with a collision consider the unimodular lattice
\[
 \Gamma=\{(s,t,s\theta-t\phi-h)\mid s,t,h\in\Z\}
\]
in a centered box of radii $C'H,C'H,C'/Z$ large enough to
contain the collision. The origin and the two signs of the nonzero
collision give at least three points. Count all points in the box. Partition the pairs by the rank of these points
(the dimension of their span) and a dyadic range $[K,2K)$ of
their number. Some class $\mathcal D$
satisfies
\begin{equation}\label{b-class}
 N^2V^2\lsim Z^2 K|\mathcal D|,\qquad
 K\ge 1,\qquad V^2/Z^2\lsim K ,
\end{equation}
since there are $O(\log Q)$ classes and $|\mathcal D|\le N^2$.
In rank three the volume bound gives $K\ll H^2/Z$. This is
impossible since $H^2Z/V^2=Q^{p-1-c_0+2v+o(1)}=o(1)$ by a
fixed power.

We show in each remaining rank that there is an integer $z$ with
\begin{equation}\label{b-dual}
 1\le z\ll QU,\qquad
 \norm{z\theta},\norm{z\phi}\ll U/Q
\end{equation}
for a common $U\le Q^{1/3}$ depending on the class.

\emph{Rank one.}
Scale $\Gamma$ by $\operatorname{diag}(H^{-1},H^{-1},Z)$ to
a lattice $\Gamma'$ of covolume $Z/H^2$. The primitive generator
$\mathbf w$ of the line in $\Gamma'$ has Euclidean length
$|\mathbf w|\ll 1/K$. Indeed at least $K$ multiples lie in a
bounded box, and even for $K\asymp1$ the actual collision gives a
nonzero multiple. The dual lattice in the plane perpendicular to
$\mathbf w$ has covolume
\[
 \operatorname{covol}\bigl((\Gamma')^*\cap\mathbf w^\perp\bigr)
   =|\mathbf w|H^2/Z .
\]
Indeed extend $\mathbf w$ to a lattice basis. The last two vectors
of the dual basis generate this plane lattice, and their cross
product is $\pm\mathbf w/\operatorname{covol}(\Gamma')$.
Applying Blichfeldt's principle \cite{Blichfeldt1914} to a disk of area
twice this covolume gives two distinct points whose difference is a nonzero
dual vector
\[
 \bigl(H(d-z\theta),H(f+z\phi),z/Z\bigr),
 \qquad d,f,z\in\Z,
\]
of length $O(H/\sqrt{ZK})$. The displayed form follows by pairing
with the three generators of $\Gamma'$. As $ZK$ grows by a power,
$z$ cannot vanish. Choose its sign positive and put $U=Q/\sqrt{ZK}$.
Then $z\ll HZ/\sqrt{ZK}\ll QU$, proving \eqref{b-dual}. By
\eqref{b-class},
\[
 U\lsim \min\bigl(Q^{(p+c_0)/2},Q^{(1-p-c_0)/2+v}\bigr)
 \le Q^{1/4+v/2},
\]
which leaves a fixed margin below $Q^{1/3}$.

\emph{Rank two.}
In the original coordinates take a basis of the intersection of
$\Gamma$ with the plane spanned by the points. Its cross product
belongs to $\Gamma^*$ since determinants of triples in $\Gamma$
are integral. Write it as $(d-z\theta,f+z\phi,z)$ with integers
$d,f,z$. Each nonzero component in absolute value is the
covolume of the projection of the plane lattice onto the other
two coordinates. This projection is injective on the plane,
so the area bound applied to the projected points gives
\[
 |z|\ll H^2/K,\qquad |d-z\theta|,|f+z\phi|\ll H/(ZK).
\]
The latter bound is $\lsim Q^{-1-c_0+2v}$ by \eqref{b-class}.
Thus again $z\ne0$. Choose $z>0$ and put
$U=QH/(ZK)\lsim Q^{2v-c_0}$. This lies below $Q^{1/3}$,
and $H^2/K\ll QU$ by $HZ\ll Y$, proving \eqref{b-dual}.

At fixed $\theta$, count the choices of $z$ and then the partners
$\phi$ by \eqref{b-count}. Substitution in \eqref{b-class} yields
\[
 N\lsim \frac{Z^2 K}{V^2}(U^2+Q^{2v}U)Q^{2v}U .
\]
For rank one the right hand side is
$\lsim Z^{1/2}Q^{4v}/\sqrt K+ZQ^{-1+6v}$.
For rank two, $KU=QH/Z$ makes it
$\lsim Q^{-c_0+4v}U^2+Q^{-c_0+6v}U\lsim Q^{8v-2c_0}$.
This proves \eqref{b-bilinear}.
\end{proof}

\subsection{The forbidden interval}

To use Lemma~\ref{b-pair}, separate $\psi(n/Y)$ by Fourier inversion
in $x=\log(n/X)$. On the box we can write this weight as
$\chi(x)\psi((X/Y)\exp x)$ for a fixed smooth compactly supported
$\chi$ equal to one throughout the possible range of $x$. Its
Fourier transform has uniformly bounded $L^1$ norm by two integrations
by parts, since $X/Y\le1$. Each frequency introduces a common
twist $(n/X)^{i\tau}$ which factors over the variables. Thus by
\eqref{b-large} we can fix one twist for which the resulting
separated product still satisfies \eqref{b-large}. Every grouping
of its variables into two sets now gives a bilinear sum as in the
lemma, with coefficients of size $Q^{o(1)}$ by the divisor bound.

The same reasoning applies if, before this separation, a flat or
logarithmic atom is split at a prefix of its ordered prime
factorization. We require a bounded number of new variables in
dyadic boxes meeting the original restrictions. Their lengths then
have product comparable with the old length. The original interval
and the ordering and stopping conditions must be retained until
separated. If these are implemented by common Perron integrals of
total absolute mass $Q^{o(1)}$, with total error $o(|\mathcal A(F)|)$ in the pairing and
factors of size $Q^{o(1)}$, the triangle inequality again gives one
choice of box and frequencies satisfying \eqref{b-large}. Indeed
there are only logarithmically many choices per length. All
coefficients remain independent of $\theta$, and
Lemma~\ref{b-pair} places no restriction on the heights of the
twists. We verify these conditions for the split used below.
For a refinement retaining \eqref{b-large}, pass to a further
subsequence on which all new length exponents converge.

\begin{proposition}\label{b-group}
For the selected product, including any such separated refinement
retaining \eqref{b-large}, no subset of the atom exponents has sum
in
\[
 [1/2-c_0,\ 1+c_0-2v).
\]
Each atom has exponent strictly below $1/2-c_0$. The atoms can be
partitioned into five groups of exponents strictly below $1/2-c_0$, any
two of which sum to at least $1+c_0-2v$. Moreover
\[
 0\le c_0\le u,\qquad w=2v-1/5\ge 7c_0/5,\qquad
 0\le u+w<1/20.
\]
\end{proposition}

\begin{proof}
If a subset has exponent $p<1+c_0-2v$, take its product as
the $s$ variable of Lemma~\ref{b-pair}. Adding $4-4v$ to the
exponents in \eqref{b-bilinear} yields
\[
 E\le\max\bigl(5-(p+c_0)/2,\ 5-p-c_0+2v,\ 4+4v-2c_0\bigr).
\]
For $p+c_0\ge 1/2$ this is at most $19/4$ since $2v<1/4$,
contrary to \eqref{b-level}. This excludes also the left endpoint.
All individual exponents are at most $5/8$ by \eqref{b-length}
and the short M\"obius support. In a split the new exponents are
nonnegative and sum to the old one. As $1+c_0-2v>3/4$, the assertion
for single atoms follows.

Starting from single atoms, merge any two groups of combined
exponent at most $1/2-c_0$ until no such pair remains. The left
endpoint exclusion keeps each group strictly below $1/2-c_0$.
For $k\le4$ final groups this would give
$2-c_0<k(1/2-c_0)\le2-4c_0$, impossible since $c_0\ge0$.
For $k\ge5$ final groups, every pair sums to at least $1+c_0-2v$,
so averaging gives
\[
 3/4<1+c_0-2v\le 2(2-c_0)/k .
\]
Thus $k=5$ and $2v\ge 1/5+7c_0/5$. The remaining assertions
follow from \eqref{b-short} and \eqref{b-level}.
\end{proof}

%% file: src/samples.tex
\section{Sampling at prime dilations}
\label{c-section}

We extract one prime variable from the smallest of the five groups
in Proposition~\ref{b-group}.  We sample its complementary sum at
dilates of the original observations, keeping the scale \(Y\)
even when the product length \(X\) is shorter.

For Dirichlet polynomials, Montgomery and Vaughan \cite{Hilbert1974}
used Hilbert's inequality to estimate the continuous mean square.
Montgomery \cite{Mont1969} studied large values at separated ordinates,
and Guth and Maynard \cite{GM2026} improved the bounds near the
three-quarter power of the length in suitable length ranges. We likewise select a separated set
of large values. The Mellin twists remain fixed across this set, so
the mean square we need is in the additive variable $\theta$.

\subsection{A prime in the smallest group}

Write \(L=1/2-c_0\), \(U=1+c_0-2v\), and let
\(h=h_1\le h_2\le\cdots\le h_5\) be the group exponents.  They sum
to \(2-c_0\), each is at most \(L\), and any two sum to at least
\(U>3/4\).  In particular
\[
 \frac{4U-(2-c_0)}{3}\le h\le\frac{2-c_0}{5},
\]
by adding the four inequalities \(h_i\ge U-h\) for \(i>1\).
The lower bound exceeds \(1/3\).

Consider any subset of the first group, of exponent \(x\).  If
\(x\le1/4\), then \(x+h_i\le3/4<U\) for every \(i>1\).
The forbidden interval \((L,U)\) forces \(x+h_i\le L\).
As \(h_5\ge U/2>3/8\), this gives \(x<1/8\).
If \(x>1/4\), then \(x+h_i>L\) for every \(i>1\), so
\[
 2-c_0\ge x+\sum_{i=2}^5 h_i\ge 4U-3x.
\]
Thus such an \(x\) exceeds \(1/3\).  There must be an atom of
exponent greater than \(1/4\) in this group.  Otherwise all its
atoms have exponents below \(1/8\), and adding them up to the first
sum exceeding \(1/8\) gives a forbidden subset in \((1/8,1/4]\).
The large atom is unique since \(h\le2/5\).  It is a flat or
logarithmically weighted variable \(m\), since the M\"obius
variables have exponents at most \(1/16\).

Set \(T_1=Q^{1/7}\).  In the prime factorization of \(m\) in
nondecreasing order, with multiplicities, stop when the running
product first reaches \(T_1\).  This gives exactly one triple
\[
 m=jpk,\qquad j<T_1\le jp,\qquad P^+(j)\le p\le P^-(k),
 \qquad p\ \text{prime},
\]
where \(P^+,P^-\) are the largest and smallest prime factors.
Omit the corresponding comparison for a unit.  Equal prime factors
in the ordered list give just one triple.  The stopping
point exists since the exponent of \(m\) exceeds \(1/3\).

Return to the product in \eqref{b-large} before separating its
smooth weight.  Take half-open dyadic intervals for \(j,p,k\), with the unit in
its own interval \([1,2)\), keeping only
boxes meeting the original restrictions.  Their product of lengths
is comparable with the original length of \(m\).  Split \(\log m\),
when present, as \(\log j+\log p+\log k\).  The restriction \(j<T_1\)
is on one variable.  For the interval on \(m=jpk\), the test
\(jp\ge T_1\) and both order comparisons, use
\[
 \mathbf 1_{A_1\le A_2}
 =\frac{1}{2\pi}\int_{-Q^{20}}^{Q^{20}}
       \left(\frac{A_2+1/2}{A_1}\right)^{\rho+i\tau}
       \frac{d\tau}{\rho+i\tau}+O(Q^{-18}),
 \qquad \rho=\frac{1}{\log Q}.
\]
For product bounds, \(A_1=jp\) or \(jpk\) and \(A_2\) is a fixed
integer, using the complement of an upper bound when necessary.
For example, \(jp\ge T_1\) is the complement of the bound
\(jp\le\lceil T_1\rceil-1\).
For the order tests the pairs are \((P^+(j),p)\) and
\((p,P^-(k))\).  In all cases the integrand factors across the
variables.  Both integers are \(O(Y)\) on these boxes, so the
absolute logarithm of the ratio is
\(\gg Q^{-2}\).  Perron's formula and integration by parts in its
two tails give the stated error.  The real powers are bounded and
each integral has kernel mass \(O(\log Q)\).  The divisor bound
gives at most \(YQ^{o(1)}\) tuples, so the total error in the
pairing is at most \(NYQ^{-18+o(1)}\).

With the common Mellin separation of the smooth weight, the
triangle inequality over \(O((\log Q)^3)\) boxes and the integrals
gives, for each \(Q\), one box and one set of shifts common to
all observations and all primes in the box, with
absolute pairing at least \(NVQ^{-o(1)}\) on the same observations
with the same phases.  The coefficients of every grouping are
divisor bounded, uniformly in the shifts.  Pass to limits for the
new exponents.  By Lemma~\ref{b-pair} and Proposition~\ref{b-group},
the forbidden interval still applies to every subset.  Keep the
original five groups, with \(j,p,k\) in place of \(m\) in the
first one.  This preserves all five group exponents.  The subset
argument again forces an atom of exponent greater than \(1/3\)
in the first group.  Only \(p\) can serve, since \(j<T_1\) and
\(k\le m/T_1\) have exponents at most \(1/7\) and
\(2/5-1/7<1/3\), respectively.  In fact \(k=1\) on the contributing
box for large \(Q\), since \(k>1\) would require \(k\ge p\) on
its intersection with the original conditions.

Write \(p\sim M\) for \(M\le p<2M\) in the resulting box and set
\(M=Q^{a+o(1)}\).  Using the lower bound for \(x=a\) and the
upper bound for \(h\), we obtain
\begin{equation}\label{c-range}
 \begin{gathered}
 a=\frac25+d,\qquad
 -\frac{4w}{3}\le\frac{5c_0-4w}{3}\le d\le-\frac{c_0}{5}\le0,\\
 B=\frac{Y}{M}=Q^{b+o(1)},\qquad b=2-a .
 \end{gathered}
\end{equation}
The complementary product \(\ell\), including \(j\), is
\(O(C_0)\), where \(C_0=X/M\le B\). The divisor bound gives
\(\sum_\ell |c_\ell|^2\lsim C_0\) for the coefficients below.
We retain the common bandwidth \(B=Y/M\) throughout. Thus the selected sum has the form
\(\sum_{p\sim M}\alpha_p C(p\theta)\) over primes, with
\(|\alpha_p|\lsim1\).  Taking absolute values in its pairing gives
\begin{equation}\label{c-weight}
 C(z)=\sum_{\ell\ll B} c_\ell \e(\ell z),\qquad
 |c_\ell|\lsim1,\qquad
 NV\lsim\sum_{\theta\in\Theta}\ \sum_{\substack{p\sim M\\p\ \text{prime}}}
                 |C(p\theta)|.
\end{equation}

\subsection{Removing repeated rational images}

Write \(P\le q<2P\) for the original denominator range,
\(P=Q^{r+o(1)}\), and set \(W=Q/P\ge1\).  For a point labelled by
the reduced fraction \(c/q\), \eqref{a-width} gives
\[
 \theta=c/q+\beta,\qquad |\beta|\ll W/Y,\qquad
 \norm{p\theta-pc/q}\ll W/B .
\]
By \eqref{a-fold} there are \(N_q\lsim Q^{2v}\) observations per
denominator, and by separation \(O(W)\) per fraction.
By Proposition~\ref{b-group}, \(w\ge7c_0/5\ge0\).
Since \(1-u\le r\le1\),
\(u+w<1/20\) and \(1/3<a\le2/5\), we have
\[
 2a<r,\qquad 2(r-a)<b<2r,\qquad
 \Delta:=a-2v-2u\ge\frac15-\frac{7w}{3}-2u>\frac1{12}.
\]

For a large fixed constant \(C_1\) put
\[
 J(z)=B\int_{|t|\le C_1W/B}
          \bigl(|C(z+t)|^2+|C'(z+t)/B|^2\bigr)\,dt .
\]
Rescaling \eqref{a-sobolev} to intervals of radius \(1/B\) gives
\(|C(p\theta)|^2\ll J(pc/q)\).  More generally, for samples within
\((C_1-1)W/B\) of \(z\) that are separated by \(\gg1/B\), their
entire sum of squares is \(O(J(z))\), by bounded overlap.
We have the estimate
\begin{equation}\label{c-sieve}
 \sum_{s\le L_1}\ \sum_{\substack{j\bmod s\\(j,s)=1}}
       J(j/s)\lsim W(B+L_1^2)C_0 .
\end{equation}
Indeed at each common displacement \(t\) these fractions remain
\(L_1^{-2}\)-separated.  Apply the additive large sieve to \(C\)
and \(C'/B\), each of coefficient square sum \(\lsim C_0\), and
integrate.  The large sieve bound here also follows by applying
local Sobolev on disjoint intervals of length comparable to
\((B+L_1^2)^{-1}\) and then Parseval.

First let \(E_1\) be the contribution to the sum in
\eqref{c-weight} from \(p\mid q\).  There are \(O(N)\) such
pairs since \(q\le Q\) has boundedly many prime divisors in this
range.  The reduced denominator of \(pc/q\) is \(s=q/p\ll P/M\).
Each reduced fraction occurs at most \(M Q^{2v+o(1)}\) times,
since the choice of \(p\) fixes \(q=sp\), with at most
\(N_q\) observations for this denominator.  Cauchy--Schwarz and
\eqref{c-sieve}, with \((P/M)^2=o(B)\), give
\[
 E_1^2\lsim N M Q^{2v} W B C_0,\qquad
 \frac{E_1^2}{(NV)^2}\lsim Q^{-a+2v+u+1-r}\le Q^{-\Delta}.
\]

For \(p\nmid q\), let \(d_{qj}\) count distinct pairs \((c,p)\)
with \(c\) an observed numerator at \(q\) and \(pc\equiv j\bmod q\).
Here \(j\) is a unit.  Two distinct such pairs must have different
numerators and different primes, as \(p<q\).  For fixed distinct
numerators \(c,c'\), at most one ordered prime pair can give a
coincidence \(pc\equiv p'c'\bmod q\).  Indeed two choices
\((p,p')\), \((s,s')\) give \(q\mid ps'-p's\).  This determinant
is \(O(M^2)=o(q)\), and both ratios are reduced.  Hence
\[
 \sum_{\substack{q,j\\d_{qj}\ge2}} d_{qj}^2
 \le 2\sum_{q,j}d_{qj}(d_{qj}-1)
 \le 2\sum_q N_q^2\lsim P Q^{4v}.
\]
For fixed \(c,p,q\), the \(O(W)\) displacements differ by
\(O(W/Y)\) and have spacing \(\gg1/Y\). Multiplication by \(p\)
gives spacing \(\gg1/B\) since \(W/B=o(1)\).
Let \(\Theta_{q,c}\) be the observations labelled by \(c/q\).
Thus \(\sum_{\theta\in\Theta_{q,c}} |C(p\theta)|^2\ll J(j/q)\) for this triple. Remove all pairs over repeated
images. By Cauchy--Schwarz their contribution \(E_2\) is
\(\ll\sqrt W\sum_{d_{qj}\ge2}d_{qj}J(j/q)^{1/2}\).
Apply Cauchy--Schwarz again and \eqref{c-sieve} with \(L_1=2P\).
Since \(B=o(P^2)\), \(W\ge1\) and \(C_0\le B\),
\[
 E_2^2\lsim W P Q^{4v}\cdot W P^2 C_0\le Q^{3+4v}B,\quad
 \frac{E_2^2}{(NV)^2}\lsim Q^{-a+2v+2u}=Q^{-\Delta}.
\]

The remaining pairs still give the lower bound in \eqref{c-weight}.
Above each reduced \(j/q\) they now have a single \((c,p)\).
Their displacements before multiplication are \(O(W/Y)\) and
separated by \(\gg1/Y\).  Since \(pW/Y=o(1)\), the images are
separated by \(\gg p/Y\gg1/B\) on the circle.  Thus the bound for
the sum of squares by \(J(j/q)\) applies without a further factor
\(W\).  Writing \(\mathcal R\) for the remaining pairs, we get
\begin{equation}\label{c-square}
 \sum_{(\theta,p)\in\mathcal R}|C(p\theta)|^2
             \lsim W P^2 C_0\le W P^2 B=Q^{1+r+b+o(1)} .
\end{equation}

\subsection{Selecting the incidences}

We select only among the pairs in \(\mathcal R\) left after both
deletions. Their contribution to \eqref{c-weight} still dominates
\(NVQ^{-o(1)}\), and \eqref{c-square} applies to their squares.
Values below one contribute \(O(NM)\), negligible compared with
\(NV\) by a power.  Since \(|C|\lsim B\), one of the remaining
\(O(\log Q)\) dyadic levels retains the lower bound in
\eqref{c-weight}.  Write this level as \(F_1\le |C(p\theta)|<2F_1\)
with \(F_1=Q^{3/2-v-a+\sigma+o(1)}\), passing to a subsequence.
By the mass lower bound and \eqref{c-square}, the number \(I_0\)
of pairs on this level satisfies
\[
 Q^{\nu-u+a-\sigma}\lsim I_0\ll NM,\qquad
 I_0 F_1^2\lsim Q^{1+r+b}.
\]
Consequently \(\sigma\ge0\) and
\[
 \nu-u+a-\sigma+3-2v-2a+2\sigma\le1+r+b,
 \qquad \sigma\le u-1+r\le u .
\]
Thin this level if necessary to \(I=Q^{\nu-u+a-\sigma+o(1)}\)
pairs \((\theta,s)\), now calling the prime \(s\).

Partition the circle into \(\lceil B\rceil\) equal half-open
cells.  Let \(y_s(\theta)\) be the centre of the cell containing
\(s\theta\), and \(n_{y,s}\) the number of retained observations
at \(s\) with this centre \(y\).  At one observation distinct
primes \(s,t\) reach different cells, since otherwise
\[
 q\ll\mathcal H_Y(\theta)
 \le |s-t|+Y\norm{(s-t)\theta}\ll M+Y/B=o(q).
\]
Every occupied cell contains a sample of size at least \(F_1\).
Local Sobolev on these cells and Parseval give
\[
 \#\{y\}\,F_1^2\ll B\int_{\T}(|C(z)|^2+|C'(z)/B|^2)\,dz\lsim B^2,
\]
where \(\#\{y\}\) counts occupied centres.

To bound the multiplicities, two observations in the same cell
at \(s\) satisfy \(\norm{s(\theta-\phi)}\le1/B\).
For \(K=\lfloor B/4\rfloor\), the normalized Fej\'er kernel
\[
 K^{-2}\left|\sum_{k=1}^K\e(kz)\right|^2
   =K^{-1}\sum_{|j|<K}(1-|j|/K)\e(jz)
\]
is nonnegative and \(\gg1\) for \(\norm{z}\le1/B\).
Extending the count to all observations in \(\Theta\) gives
\[
 \sum_{y,s} n_{y,s}^2
 \ll \frac{MN^2}{B}+\frac1B\sum_{s\sim M}\sum_{1\le j<K}
       \left|\sum_{\theta\in\Theta}\e(js\theta)\right|^2
 \lsim \frac{MN^2}{B}+\frac{YN}{B}.
\]
Indeed \(js\ll MB=Y\) has divisor-bounded multiplicity and the
dual additive large sieve, which interchanges points and
frequencies as in Montgomery \cite{Dual1978}, applies at separation \(\gg1/Y\).
Since \(\nu-u<5/4<b\), we have \(N\le B\).  In sum, for the prime
and complementary lengths in \eqref{c-range} we have obtained
\begin{equation}\label{c-samples}
 \begin{gathered}
 I=Q^{\nu-u+a-\sigma+o(1)},\qquad 0\le\sigma\le u,\\
 \#\{y\}\lsim Q^{\nu-2\sigma},\qquad
 \sum_{y,s}n_{y,s}^2\lsim MN .
 \end{gathered}
\end{equation}

%% file: src/graph.tex
\section{A graph on pairs of observations}
\label{d-section}

We use the incidences from \eqref{c-samples}, with \(MB=Y\).
Distinct cell centres \(y_s(\theta)\) are separated by \(\gg 1/B\).
For two primes \(s,t\) we will form a graph whose vertices are
pairs of observations \((\theta,\phi)\) with \(s\theta,t\phi\) in
one cell.  Its edges will carry two more prime labels.  To find
primes giving a large minimum degree, we first count with all four
primes varying, keeping every pair of observations at each cell.

\subsection{Degrees and pairs of walks}

Write \(I\) for the number of retained incidences, updating it after
each of the following three selections.  We preserve the exponent
\(I=Q^{\nu-u+a-\sigma+o(1)}\), where \(\nu=1+2v\).
First discard the classes \((y,s)\) of multiplicity exceeding
\(2\sum_{y,s}n_{y,s}^2/I\).  This loses at most half the incidences
and leaves \(n_{y,s}\lsim Q^\sigma\) by \eqref{c-samples}.
Select one dyadic range of the numbers of incidences per prime,
then one dyadic range of the numbers per cell.  At each step one of
the \(O(\log Q)\) ranges retains at least the average share of the
incidences.  Let \(\mathcal P\) be the primes at the first selection
and \(\mathcal Y\) the cells at the second.  Passing to a subsequence
for the exponents, put
\begin{equation}\label{d-degrees}
\begin{aligned}
 |\mathcal P|&=Q^{a-\pi_0+o(1)}, & |\mathcal Y|&=Q^{n+o(1)},\\
 n&=\nu-2\sigma-e_0, & r_0&=u-e_0,\\
 0&\le\pi_0\le\sigma, & 0&\le e_0\le u-\pi_0 .
\end{aligned}
\end{equation}
Indeed there are \(O(M)\) primes and \(\lsim Q^{\nu-2\sigma}\)
cells available.  Each prime occurs at most \(N\) times and each
cell at most \(Q^{\sigma+o(1)}|\mathcal P|\) times.  These bounds give
the indicated ranges.  The incidence counts \(I_s,I_y\) at a prime
or a cell now satisfy
\[
 I=Q^{n+a+\sigma-r_0+o(1)},\qquad
 I_s\lsim Q^{n+\sigma-r_0+\pi_0},\qquad I_y\lsim Q^{a+\sigma-r_0}.
\]
The upper bound at a prime persists through the cell selection,
even if some primes lose all their incidences.

For distinct \(s,t\in\mathcal P\) let \(v_{st}\) count the ordered
pairs \((\theta,\phi)\) with retained incidences satisfying
\(y_s(\theta)=y_t(\phi)\).  Set \(v_{ss}=0\) and
\(n_*=n+2\sigma-2r_0=\nu-2u+e_0\).  Summing first over the
possibilities for the second observation gives
\begin{equation}\label{d-vertices}
 \sum_t v_{st}\le I_s\max_y I_y\lsim Q^{n_*+a+\pi_0},\qquad
 \sum_{s,t}v_{st}\le I\max_y I_y\lsim Q^{n_*+2a}.
\end{equation}

We will use the following rounding observation several times.
If \(p,t\asymp M\) are coprime and
\(\norm{ph},\norm{th}\ll 1/B\), the nearest integers \(i,j\)
to \(ph,th\) satisfy \(\abs{ti-pj}\ll M/B=o(1)\).  Hence
\(i/p=j/t\) is an integer and \(\norm{h}\ll 1/(MB)=1/Y\).
In particular prescribing cells at two distinct primes leaves
\(O(1)\) choices of an observation, by separation of \(\Theta\).

Consider walks \((p,\theta,s)\) with both incidences retained and
\(p\ne s\).  By Cauchy--Schwarz on the observations their number
\(L_1\) satisfies
\[
 L_1\ge I^2/N-I\gg I^2/N=Q^{n+2a-r_0+o(1)},
\]
since \(I/N=Q^{a-\sigma+o(1)}\) grows by a power.
Pair the walks in order within each class \((p,y_s(\theta))\).
There are at least \(L_1^2/(|\mathcal P||\mathcal Y|)\) pairs.
For a second walk with the same second label \(s\), its observation
is one of the \(n_{y_s(\theta),s}\lsim Q^\sigma\) choices.
These pairs are negligible since
\(Q^{a-r_0+\pi_0}\lsim L_1/(|\mathcal P||\mathcal Y|)\)
and \(a-r_0+\pi_0>\sigma\).

For \(E=(y,y',s,t)\) with \(s\ne t\), let \(d_{p,E}\) count
the remaining ordered pairs of walks with
\[
 y_p(\theta)=y,\qquad y_p(\phi)=y',\qquad
 y_s(\theta)=y_t(\phi),\qquad p\notin\{s,t\}.
\]
The first observation has at most \(Q^{\sigma+o(1)}\) choices and
fixes the common cell.  The second is then prescribed at \(p,t\).
Consequently
\begin{equation}\label{d-walks}
 d_{p,E}\lsim Q^\sigma,\qquad
 Q^{n+3a-2r_0+\pi_0}\lsim\sum_{p,E}d_{p,E}.
\end{equation}

\subsection{Restricting the prime pairs and interchanging labels}

Every record counted by \(d_{p,E}\) has \(1\le v_{st}\le N^2\).
Select a dyadic range for \(v_{st}\) retaining the lower bound in
\eqref{d-walks}, with a logarithmic loss.  Write its lower endpoint
as \(Q^{\rho+o(1)}\) and let \(\mathcal L\) consist of all ordered
pairs in this range.  It is symmetric since
\(v_{st}=v_{ts}\).  Put
\[
 \xi=(\rho-n_*-2\pi_0)_+,\qquad m_*=n_*+2\pi_0+\xi .
\]
On \(\mathcal L\) we have \(v_{st}\lsim Q^{m_*}\), and its
maximum degree satisfies
\[
 \Delta\lsim Q^{a-\pi_0-\xi}.
\]
For \(\xi=0\) use \(|\mathcal P|\), and otherwise divide the first
bound in \eqref{d-vertices} by the lower end of the dyadic range.

Let \(\mathcal E\) be the set of \(E\) with \((s,t)\in\mathcal L\)
and some \(d_{p,E}>0\).  For each such \(E\),
\(\norm{sy-ty'}\ll M/B\), by comparing \(sy,ty'\) with
\(sp\theta,tp\phi\) and using the common cell of \(s\theta,t\phi\).
Choose \(J=\lfloor cB/M\rfloor\) with \(c>0\) sufficiently small.
The normalized Fej\'er kernel
\[
 \frac{1}{J^2}\left|\sum_{k=1}^J \e(k\beta)\right|^2
   =\frac1J\sum_{|j|<J}(1-|j|/J)\e(j\beta)
\]
is nonnegative.  For the differences \(\beta=sy-ty'\) in question,
we may ensure \(J\norm{\beta}\le1/8\), so the kernel is at least
\(1/2\) by taking real parts.  Sum over all \(y,y'\)
in \(\mathcal Y\) and \((s,t)\in\mathcal L\).
At nonzero frequencies use
\(2|z_s z_t|\le |z_s|^2+|z_t|^2\) along the pairs of \(\mathcal L\),
where \(z_s=\sum_{y\in\mathcal Y}\e(jsy)\).  Symmetry gives
\[
 |\mathcal E|\ll
 \frac{|\mathcal P|\Delta}{J}|\mathcal Y|^2+
 \frac{\Delta}{J}\sum_{s\in\mathcal P}\sum_{1\le j<J}
       \left|\sum_{y\in\mathcal Y}\e(jsy)\right|^2 .
\]
The frequencies \(js\ll B\) have divisor-bounded multiplicity.
Thus the double sum is \(\lsim B|\mathcal Y|\) by the dual additive
large sieve on the separated centres.  Relative to
\(\Delta B|\mathcal Y|/J\), the first term has exponent
\(n+a-b-\pi_0\le \nu-2\sigma+a-b\).  It follows that
\begin{equation}\label{d-support}
 |\mathcal E|\lsim Q^{n+2a-\pi_0-\xi+\lambda},\qquad
 \lambda:=(2d+w-2\sigma)_+\le w .
\end{equation}
Here \(w\ge0\) by Proposition~\ref{b-group} and \(d\le0\) by \eqref{c-range}.

With \(L_2=\sum_{E\in\mathcal E}\sum_p d_{p,E}\), Cauchy--Schwarz
gives \(\sum_{E\in\mathcal E}(\sum_p d_{p,E})^2\ge L_2^2/|\mathcal E|\).
The contribution with coincident primes is at most
\(Q^{\sigma+o(1)}L_2\).  It is smaller by a power, since by
\eqref{d-walks} and \eqref{d-support} the lower exponent of
\(L_2/|\mathcal E|\) is at least
\(a-2r_0+2\pi_0+\xi-\lambda>\sigma\).
Here \(a>1/3\), \(r_0,\sigma\le u\), and \(u+w<1/20\).
We obtain
\begin{equation}\label{d-rectangles}
 Q^{n+4a-4r_0+3\pi_0+\xi-\lambda}
 \lsim \sum_{E\in\mathcal E}\sum_{p_1\ne p_2}d_{p_1,E}d_{p_2,E}.
\end{equation}

Now fix \((s,t)\in\mathcal L\) and use the \(v_{st}\) ordered
observation pairs as vertices.  Each term counted on the right of
\eqref{d-rectangles} for this \(s,t\) gives a directed edge
from \((\theta_1,\phi_1)\) to \((\theta_2,\phi_2)\), labelled
\((p_1,p_2)\), with
\[
 y_{p_1}(\theta_1)=y_{p_2}(\theta_2)=y,\qquad
 y_{p_1}(\phi_1)=y_{p_2}(\phi_2)=y'.
\]
The endpoints and ordered labels recover both cells and both pairs
of walks.  Reversal interchanges the labels, so the graph is closed
under reversal.  These counts allow coincident cells.

Divide \eqref{d-rectangles} by the total vertex bound in
\eqref{d-vertices}.  Some pair \(s,t\) has average outdegree
at least \(Q^{2a-H-o(1)}\), where
\[
 H=2r_0+2\sigma-3\pi_0-\xi+\lambda .
\]
Successively delete any vertex of outdegree below one quarter
of this original average and all its incident edges.  Each deletion
costs at most twice the current outdegree in directed edges, so a
nonempty graph \(G\) remains. It is induced on the surviving
vertices. Every retained edge therefore still has its reverse with the
labels interchanged, and indegree equals outdegree at each vertex.  Write \(V_G,E_G\) for its numbers of
vertices and directed labelled edges, and \(D_*\) for its minimum
outdegree.  Then
\begin{equation}\label{d-graph}
 V_G\lsim Q^{m_*},\qquad Q^{2a-H}\lsim D_*,\qquad
 E_G\ge V_G D_* .
\end{equation}
Given the initial vertex and both labels, the first terminal
observation has at most \(Q^{\sigma+o(1)}\) choices.  It fixes the
terminal common cell, so the second observation is prescribed at
the distinct primes \(t,p_2\) and has \(O(1)\) choices.  Thus
prescribing one label in either position costs at most
\(Q^{a+\sigma+o(1)}\) outgoing edges per vertex.  This is smaller
than \(D_*\) by a power since \(H+\sigma\le 5u+w<a\).

\subsection{Lifting the vertices to the circle}

From here on denote the fixed primes by \(p_1,p_2\) and the
variable ordered edge labels by \(s,t\).  All four are distinct.
We now use \(P\) for the product \(p_1p_2\) and put
\(A=BP=Q^{b+2a+o(1)}\).
Write a vertex as \(x=(\theta_1(x),\theta_2(x))\) and let
\(y(x)=y_{p_i}(\theta_i(x))\) be its common cell centre.
Use representatives in \([0,1)\).  By the Chinese remainder
theorem there is a unique integer \(0\le K_x<P\) congruent modulo \(p_i\)
to the nearest integer to \(p_i\theta_i(x)-y(x)\) for \(i=1,2\).
Set \(\alpha_x=(y(x)+K_x)/P\) and write
\(\mathcal H_A(\alpha)=\min_{k\in\N,\,k\ge1}(k+A\norm{k\alpha})\).
The first two estimates hold for every vertex \(x\), and the last
for every directed edge \(x\xrightarrow{s,t}z\):
\begin{equation}\label{d-lifts}
\begin{aligned}
 \norm{\theta_i(x)-(P/p_i)\alpha_x}&\ll 1/Y\qquad(i=1,2),\\
 Q^r&\lsim \mathcal H_A(\alpha_x),\qquad r\ge 1-u,\\
 s\alpha_x-t\alpha_z&=j_{xz}+O(M/A),\qquad j_{xz}\in\Z .
\end{aligned}
\end{equation}
Indeed the first bound follows by dividing the cell error by
\(p_i\).  For every positive integer \(k\) it gives
\[
 k+Y\norm{k\theta_1(x)}\ll k+A\norm{k\alpha_x}.
\]
Taking minima and using the original physical denominator bound
proves the second assertion.  For \(h=s\alpha_x-t\alpha_z\)
the contacts \(y_s(\theta_i(x))=y_t(\theta_i(z))\) and the first
bound give \(\norm{(P/p_i)h}\ll 1/B+M/Y\ll 1/B\) for both \(i\).
The rounding observation gives \(\norm{h}\ll 1/Y\asymp M/A\).
The nearest integer \(j_{xz}\) depends on the labels and changes
sign on reversal.  Finally, an arc of length \(O(1/A)\) contains
the lifts of \(O(1)\) vertices.  Each projected observation then
lies in an arc of length \(O(1/Y)\), where separation applies.

Fix \(0<\eta<b\). Use \(W\) here for an approximation budget
in the range \(1\le W\le Q^{b-\eta}\), so \(W/B=o(1)\) by a power.
Since \(b=2-a<5/3\), this range is within that of \eqref{a-fold}.  In the following estimates \(q\) runs
over positive integers independently of the original denominators.
With \(g=1-2v\) we claim
\begin{equation}\label{d-counts}
\begin{aligned}
 \#\{x:\norm{q\alpha_x}\le W/A\}
      &\lsim WQ^{-g} &&(1\le q\le W),\\
 \#\{1\le q\le W:\norm{q\alpha_x}\le W/A\}
      &\lsim W^2/A+WQ^{-r} &&(x\in G).
\end{aligned}
\end{equation}
Subpower enlargements of the cutoffs are allowed by enlarging \(W\).
For fixed \(q\), since \(A\asymp p_2Y\), the first projection
in \eqref{d-lifts} gives
\(\norm{q\theta_1(x)}\ll W/Y\).  By \eqref{a-fold} this allows
at most \(Q^{-g+o(1)}W\) first observations.  Each fixes \(y(x)\)
and \(K_x\bmod p_1\).  The integer \(h\) nearest to \(qy(x)\)
satisfies
\[
 |qy(x)-h|\le W/B,\qquad h+qK_x\equiv 0\pmod P,
\]
by multiplying the approximation to \(q\alpha_x\) by \(P\).
If \(p_2\nmid q\), this fixes \(K_x\bmod p_2\) as well, hence
the lift, which has bounded multiplicity.  If \(p_2\mid q\), use
instead the projection at the integer \(q/p_2\),
\[
 \norm{(q/p_2)\theta_1(x)}
   \le \norm{q\alpha_x}+O(q/(p_2Y))\ll W/(p_2Y).
\]
Now \eqref{a-fold} with budget \(W/p_2\) saves a factor \(p_2\),
more than the \(Q^{\sigma+o(1)}\) possibilities for the second
observation at \((y(x),p_2)\).  This includes \(P\mid q\).

For fixed \(x\) count the nonzero points in the box
\([-W,W]^2\) of the lattice
\[
 \{(q,A(q\alpha_x-h)):q,h\in\Z\}
\]
of covolume \(A\).  If they span the plane, triangulate their
convex hull using all lattice points in the box, including the
origin.  Each triangle has area at least \(A/2\), giving
\(O(W^2/A)\) points.  If they lie on a line, each nonzero lattice
vector has length at least \(Q^{r-o(1)}\) by \eqref{d-lifts} for
\(q\ne0\) and by \(A\) for \(q=0\).  Excluding the origin gives
at most \(Q^{-r+o(1)}W\) points in this case, proving \eqref{d-counts}.

%% file: src/paths.tex
\section{Paths of length two and rational approximations}
\label{e-paths}

We continue with the graph \(G\) of \eqref{d-graph} and the lifts
\(\alpha_x\) of \eqref{d-lifts}. Many paths between a pair of
vertices force a common denominator for approximations to the two
lifts. This denominator extends to the middle of every such path.
We can then count pairs of paths by exchanging the roles of endpoints
and middle vertices.

\subsection{Pairs with many paths}

Recall that \(g=4/5-w\), \(\nu=6/5+w\), \(a=2/5+d\),
\(-4w/3\le d\le0\), \(b=2-a\) and \(A=Bp_1p_2\).
In particular \(1/3<a\le2/5\) and \(A\asymp BM^2\). Write
\begin{equation}\label{e-z}
 z_* = m_*+2H
     = \nu+2u+4\sigma-3e_0-4\pi_0-\xi+2\lambda .
\end{equation}
As \(0\le\sigma\le u\), \(\lambda=(2d+w-2\sigma)_+\le w\)
and \(u+w<1/20\), we have
\[
 H\le 4u+w<1/5-3w,\qquad
 z_*\le 6/5+6u+3w<3/2-3w .
\]
Also \(z_*<4a\le b\). Indeed, for \(\lambda=0\) we have
\(z_*-4a\le-2/5+6u+19w/3<0\). For \(\lambda>0\), substituting
for \(\lambda\) cancels \(4d\) and gives
\(z_*-4a\le-2/5+2u+3w<0\).

Count ordered paths
\[
              x\xrightarrow{s,t}z\xrightarrow{\ell,f}y
\]
in \(G\) with four distinct prime labels. Here \(x,z,y\) denote
vertices, which may coincide. From each first edge we can continue at the middle vertex
with the loss of at most \(Q^{a+\sigma+o(1)}\) choices by the
bound for a prescribed label. This is negligible since
\(H+\sigma\le5u+w<1/4<a\).
Group the ordered endpoint pairs according to the number of paths
between them. Choose a dyadic interval \([D_1,2D_1)\) maximizing
the total number \(\mathcal P_0\) of paths retained. There are
\(O(\log Q)\) choices, so by the minimum degree bound
\begin{equation}\label{e-lower}
     V_G Q^{4a-2H}\lsim E_G Q^{2a-H}\lsim \mathcal P_0
                  \le 2D_1 V_G^2 .
\end{equation}
Since \(V_G\lsim Q^{m_*}\), this gives
\begin{equation}\label{e-budget}
       Z=\frac{M^4}{D_1}\lsim Q^{z_*},\qquad
       Q^{4a-z_*}\lsim D_1 .
\end{equation}
In particular \(D_1\) grows by a fixed power of \(Q\).

Use \(j_{xz}\) for the integer in \eqref{d-lifts}, with the
edge labels understood. In this section \(U,V\) denote products
of labels. Put
\[
 U=s\ell,\qquad V=tf,\qquad J=\ell j_{xz}+t j_{zy}.
\]
Composing the edge relations gives
\begin{equation}\label{e-compose}
       U\alpha_x-V\alpha_y-J=O(M^2/A),\qquad U,V\asymp M^2 .
\end{equation}
Call a path primitive if \((U,V)=1\). This holds for all the paths
just selected. Later we allow repeated primes within either product.

For fixed endpoints and fixed coprime products \(U,V\), there are
\(O(1)\) paths. Indeed there are at most four ordered factorizations.
For each choice, differences \(\delta\) of possible middle angles
satisfy \(\norm{t\delta},\norm{\ell\delta}\ll M/A\).
If \(i,k\) are the respective nearest integers, then
\(\abs{\ell i-tk}\ll M^2/A=o(1)\), so \(\ell i=tk\).
As \((t,\ell)=1\), this gives \(\norm{\delta}\ll1/A\).
The bounded number of vertices in any arc of this length proves
the assertion. The endpoints and ordered labels on an edge
determine the edge.

\subsection{A plane for each selected pair}

We use the following elementary volume bound. If the points of a
lattice \(\Lambda\) in a symmetric box \(K\) about the origin span
\(\R^k\), their number is \(O_k(\operatorname{vol}(K)/\det\Lambda)\).
Indeed, choose \(k\) independent such points and let \(\Lambda_0\)
be the sublattice they generate. Within one coset of \(\Lambda_0\),
translate the half-open fundamental parallelepiped of this basis
by every point of the coset in \(K\). The translates are disjoint
and lie in \((k+1)K\).
Sum this volume estimate over the
\(\det\Lambda_0/\det\Lambda\) cosets.

For a selected pair \((x,y)\), map the integer triples \((U,V,J)\)
to
\[
                 (U,V,U\alpha_x-V\alpha_y-J).
\]
The image lattice has covolume one. By \eqref{e-compose}, the
first two coordinates of a path point are \(O(M^2)\) and the last
is \(O(M^2/A)\).
There are \(\gg D_1\) distinct product pairs by bounded
multiplicity. These pairs span \(\R^2\), since a line through zero
contains at most one positive coprime pair. If the path points
spanned three dimensions,
the volume bound would give \(D_1\ll M^6/A\). This is impossible
since
\[
              \frac{M^6}{AD_1}\asymp \frac{Z}{B}=o(1).
\]
Thus the original integer triples span a plane through zero.

For this pair there are integers \(q,h_x,h_y\) with
\begin{equation}\label{e-plane}
 \begin{gathered}
    U h_x-V h_y=qJ \quad\text{for every selected path from }x\text{ to }y,\\
    (q,h_x,h_y)=1,\qquad 1\le q\ll Z,\qquad
    \abs{q\alpha_x-h_x},\ \abs{q\alpha_y-h_y}\ll Z/A .
 \end{gathered}
\end{equation}
Here \(q\) is a new denominator attached to the pair.
The integer points of the plane form a lattice of rank two,
since the plane is spanned by integer vectors. Take a basis
of this lattice and write its two vectors as rows, with columns
\(\mathbf u,\mathbf v,\mathbf j\). Order them so that
\(q=\det(\mathbf u,\mathbf v)>0\). Then
\[
  h_x=\det(\mathbf j,\mathbf v),\qquad
  h_y=-\det(\mathbf u,\mathbf j)
\]
give \(q\mathbf j=h_x\mathbf u-h_y\mathbf v\), proving the plane
equation. With
\(\mathbf c=\alpha_x\mathbf u-\alpha_y\mathbf v-\mathbf j\),
the other two determinants are
\[
 \det(\mathbf c,\mathbf v)=q\alpha_x-h_x,\qquad
 \det(\mathbf u,\mathbf c)=-q\alpha_y+h_y .
\]
Each nonzero determinant in absolute value is the covolume of the
projected lattice on the corresponding coordinate pair after the
change of variables. Such a projection is injective on the plane,
so its box contains \(\gg D_1\) distinct points spanning two
dimensions. The volume bound gives \(O(M^4/D_1)\) for \(q\)
and \(O(M^4/(AD_1))\) for the other determinants. A zero
determinant satisfies its bound as well. Dividing the three
integers by their common divisor preserves all these bounds.

\subsection{Reduction of the two fractions}

Fix one triple from \eqref{e-plane} per selected pair. We remove
whole pairs, measuring each loss against the first quantity in
\eqref{e-lower}. The two counts in \eqref{d-counts} apply up to
any fixed multiple of \(Z\). Indeed \(z_*<4a\le b\), so we
can take \(\eta=(b-z_*)/2\) in those counts.
For a given \(x\), let \(\mathcal Q_x\) be the set of denominators
arising from its selected pairs. By the second of \eqref{d-counts},
\begin{equation}\label{e-options}
            \abs{\mathcal Q_x}\lsim Z^2/A+ZQ^{-r}\lsim Q^{3/5}.
\end{equation}
Indeed \(r\ge 1-u\), so \(z_*-r<11/20\), and
\(2z_*-b-2a\le3/5-6w-d\le3/5\).

If a prime \(p\) divides \((q,h_y)\), then \(p\nmid h_x\)
by primitivity of the triple. Thus \(p\mid U\), so \(p\asymp M\).
Since \(q\ll Z\lsim Q^{3/2}\) and \(a>1/3\), each \(q\)
has at most four distinct prime divisors of this size for large \(Q\).
Now \(\norm{(q/p)\alpha_y}\ll Z/(pA)\). At the fixed denominator
\(q/p\), the first of \eqref{d-counts} with budget a constant
multiple of \(Z/p\) gives \(\lsim (Z/p)Q^{-g}\) choices of \(y\).
Each such pair carries fewer than \(2D_1\) paths. Thus the number
\(\mathcal B_x\) of paths discarded for this reason at \(x\) satisfies
\[
           \mathcal B_x\lsim Q^{3/5-g}ZD_1/M
           \lsim Q^{4a+3/5-g-a}.
\]
This saves a fixed power against \(Q^{4a-2H}\), since
\[
             2H+3/5-g-a\le -1/5-11w/3 .
\]
Interchanging the two ends gives the same bound for \((q,h_x)>1\).

For a vertex \(i\) and an integer numerator \(h_i\) write
\[
       \Delta_i=A(q\alpha_i-h_i),\qquad W_i=q+\abs{\Delta_i}.
\]
Next remove pairs with \(W_x\le Q^{6/5}\) or \(W_y\le Q^{6/5}\).
At a fixed \(x\), we have
\[
  \#\{(q,h_x)\in\N\times\Z \mid q>0,\ (q,h_x)=1,\ W_x\le Q^{6/5}\}
           \ll 1+ Q^{12/5}/A\lsim Q^{-d}.
\]
Indeed the lattice of \((q,A(q\alpha_x-h_x))\) has covolume \(A\).
Use the volume bound in dimension two, while on a line through
zero there is at most one reduced fraction of positive denominator.
At the other endpoint use the full budget \(O(Z)\) for this \(q\).
The loss per \(x\) is then \(\lsim Q^{-d-g} ZD_1\), again negligible
since \(2H-d-g\le-2/5-11w/3\). The argument at \(y\) is identical.
Summing these losses over the \(V_G\) vertices costs at most
\(V_G Q^{4a-2H-1/5+o(1)}\). By \eqref{e-lower}, at least
\(\mathcal P_0/2\gtrsim E_G Q^{2a-H}\) paths remain for large \(Q\).

\subsection{The middle vertex and the rows}

For a remaining pair, both numerators are units modulo \(q\).
By \eqref{e-plane} any prime common to \(q\) and \(UV\) would
divide both products. Thus every label is a unit modulo \(q\).
The exact equation now gives
\[
       \ell(s h_x-qj_{xz})=t(f h_y+qj_{zy}).
\]
Since \((t,\ell)=1\), there is a common integer
\begin{equation}\label{e-middle}
       h_z=\frac{s h_x-qj_{xz}}{t}
           =\frac{f h_y+qj_{zy}}{\ell},\qquad (q,h_z)=1 .
\end{equation}
The unit assertion follows by reducing the first relation modulo
\(q\). The lift relations and \eqref{e-middle} yield
\[
        s\Delta_x-t\Delta_z=O(Mq),\qquad
        \ell\Delta_z-f\Delta_y=O(Mq).
\]
All four primes are comparable to \(M\). Hence
\(W_x\asymp W_z\asymp W_y\), including when a displacement is zero.

Assign each surviving pair, with all its paths, to its \(q\) and
the dyadic \(W\) with \(W\le W_x<2W\). In particular
\begin{equation}\label{e-range}
                     Q^{6/5}\ll W\ll Z .
\end{equation}
For fixed \(W\), define the row at \(q\) to contain every vertex
\(i\) admitting an integer \(h_i\) coprime to \(q\) with
\(q+A\abs{q\alpha_i-h_i}\asymp W\). Use fixed comparison constants
wide enough to include all three vertices of every assigned path.
The numerator is unique since \(W/A=o(1)\).
Include every edge of \(G\) between row vertices with labels
\(s,t\) coprime to \(q\) and satisfying
\[
                    s h_x-t h_z=qj_{xz}
\]
in the direction \(x\to z\). These rows are closed under edge
reversal, since reversal exchanges the labels and negates the
rounding integer. Write \(n_q,E_q\) for the vertex and directed
edge counts of such a row. Then
\begin{equation}\label{e-edge}
       n_q\lsim WQ^{-g},\qquad
       \sum_q E_q\ll E_G\left(1+\frac{W^2}{MA}\right).
\end{equation}
The first bound follows from \eqref{d-counts} at budget \(O(W)\).
For the second, fix an edge from \(x\) to \(z\). The condition
\[
                s h_x\equiv q j_{xz}\pmod t
\]
cuts out a sublattice of index \(t\) in the integer pairs
\((q,h_x)\), since \((s,t)=1\). After mapping to
\((q,A(q\alpha_x-h_x))\), its covolume is \(tA\).
The possible vectors lie in a box of radius \(O(W)\).
If they span the plane, the volume bound gives \(O(W^2/(MA))\)
choices. On a line, reduction and positivity of \(q\) leave at
most one. Summing over the edges proves \eqref{e-edge}.

\subsection{Counting with variable degrees}

\begin{lemma}\label{e-rows}
Put \(L_*=M^4/W\). In the row at \(q\) let \(P_q\) count the
paths assigned to that row. Then
\[
             P_q\ll E_q\,\frac{\sqrt{n_q}\,L_*}{\sqrt{D_1}} .
\]
\end{lemma}

\begin{proof}
First bound all primitive paths in this row, assigned or not, between fixed vertices
\(x,y\). Each path satisfies the exact product equation in
\eqref{e-plane} by composition, and \eqref{e-compose} gives
\[
                  U\Delta_x-V\Delta_y=O(M^2q).
\]
If the family is nonempty, fix one primitive path with products \(U_0,V_0\).
The integer \(K=UV_0-U_0V\) is a multiple of \(q\), by eliminating
\(h_y\) from the exact equations and using \((q,h_x)=1\).
Eliminating \(\Delta_y\) gives
\(\abs{K\Delta_x}\ll M^4q\). Together with
\(\abs{K}\ll M^4\) and \(q+\abs{\Delta_x}\asymp W\), this gives
\[
                        \abs{K}\ll M^4q/W .
\]
For a given \(K\), the product pairs differ by integer multiples
of \((U_0,V_0)\), since this pair is primitive. Both reference
coordinates are comparable to \(M^2\), leaving \(O(1)\) possibilities.
By the bounded multiplicity after \eqref{e-compose} there are
\(O(1+L_*)=O(L_*)\) paths, as \(L_*\gg D_1\).

If a prime divides both \(U_0,U\) or both \(V_0,V\), it also
divides \(K\). This prime is coprime to \(q\) and has size
\(\asymp M\). Summing over the at most four primes in the
reference path, the number of such partners is \(O(1+L_*/M)\).
Moreover,
\[
             \frac{L_*}{MD_1}=\frac{Z}{WM}\lsim Q^{-1/30},
\]
where we used \eqref{e-range}, \(z_*\le3/2\) and \(a\ge1/3\).
Thus the excluded count is smaller than \(D_1\) by a fixed power.

Fix a row vertex \(z\). Let \(T(z)\) count the assigned paths with
middle vertex \(z\), and let \(d_q(z)\) be its outdegree in the row.
Reversing the first edge records such a path as an ordered pair
of outgoing edges at \(z\). Thus
\[
                T(z)\le d_q(z)^2 .
\]
Use each such path through \(z\) as the reference path for the
exclusion above. Pair it with assigned paths having the same
endpoints \(x,y\), allowing the second middle vertex \(z'\) to
range over the whole row. All paths of a surviving endpoint pair
were assigned together. Of its at least \(D_1\) paths, at least
\(D_1/2\) remain after the exclusion just proved. Hence we obtain
at least \(D_1 T(z)/2\) ordered pairs with
\((U,U')=(V,V')=1\), where the primed labels refer to the second
path.

Rotate each pair to obtain the ordered paths \(z\to x\to z'\)
and \(z\to y\to z'\)
with product pairs
\[
                (t s',s t'),\qquad (\ell f',f\ell').
\]
Both pairs are primitive. For the first this uses the distinct
labels on each edge and \(s\ne s'\), \(t\ne t'\). For the second
use \(\ell\ne\ell'\), \(f\ne f'\) in the same way.
Primes can repeat within one rotated product. The two ordered
labelled paths recover the original ones by reversing the
appropriate edges, even if vertices coincide. With \(z\) fixed,
there are at most \(n_q\) choices of \(z'\). Both new paths lie
in the row, so the bound for all primitive paths gives
\[
              D_1 T(z)\ll n_q L_*^2 .
\]
Taking the geometric mean of the two bounds for \(T(z)\) and
summing over the row yields
\[
       P_q=\sum_z T(z)
       \ll \frac{\sqrt{n_q}\,L_*}{\sqrt{D_1}}\sum_z d_q(z)
       = E_q\,\frac{\sqrt{n_q}\,L_*}{\sqrt{D_1}} .
\]
\end{proof}

\subsection{The fourth moment}

\begin{proposition}\label{e-conclusion}
Under Dirichlet GRH, for fixed \(\psi\), every \(\eps>0\) and sufficiently large \(Y\), the discrepancy satisfies
\[
              \int_{\T}\abs{D(\theta)}^4\,d\theta
                          \ll_{\eps,\psi} Q^{19/4+\eps}.
\]
\end{proposition}

\begin{proof}
To finish the contradiction, sum Lemma~\ref{e-rows} over \(q\)
for fixed \(W\). By \eqref{e-edge} and \(D_1=M^4/Z\) we get
\[
     \frac{\sum_q P_q}{E_G Q^{2a-H}}
       \lsim Q^{H-g/2}\sqrt{\frac{Z}{W}}
                  \left(1+\frac{W^2}{MA}\right).
\]
For the first term, \(Z/W\lsim Q^{3/10}\) by \eqref{e-range}.
Its exponent is at most
\[
                H-g/2+3/20\le-1/20-5w/2 .
\]
For the second, \(\sqrt{Z/W}\,W^2\ll Z^2\).
Since \(MA\asymp BM^3\), its exponent is at most
\begin{align*}
 H-g/2+2z_*-3a-b
   &= -4/5+6u+10\sigma-8e_0-11\pi_0-3\xi
                         +5\lambda+5w/2-2d\\
   &\le -4/5+16u+61w/6 \le 16(u+w-1/20)\le -16\delta .
\end{align*}
Here we used \(\sigma\le u\), \(\lambda\le w\), \(d\ge-4w/3\)
then \(w\ge0\) by Proposition~\ref{b-group} and the fixed inequality \(u+w\le1/20-\delta\)
from Section~\ref{a-observations}. Both bounds save a fixed power along
the chosen sequence. There are only \(O(\log Q)\) dyadic values
of \(W\), and every surviving path was assigned once. This
contradicts \eqref{e-lower} after the deletions. The preceding
reductions produced such a graph from any fixed power excess
over \(Q^{19/4}\) in the fourth moment of \(D\), proving the
proposition.
\end{proof}

%% file: src/transfer.tex
\section{Passage to the additive convolution}
\label{f-section}

We now prove Theorem~\ref{thm-main}. In this section all estimates
hold for arbitrary sufficiently large \(Y\). Here \(A\lsim B\)
means \(A\ll_\eta Y^\eta B\) for every fixed \(\eta>0\).
For an integrable \(F\) on the circle write
\(\widehat F(n)=\int_{\T}F(\theta)\e(-n\theta)\,d\theta\).
Throughout \(X_0<n\le 2X_0=Y/2\), the two positive summands of \(n\)
lie where the weight equals one. Hence
\[
 \widehat{S^2}(n)=R(n)=\sum_{\substack{j+k=n\\j,k\ge1}}\Lambda(j)\Lambda(k),
 \qquad \widehat{T^2}(n)=n-1 .
\]
We use \(S^2=D^2+2M_0D+M_0^2\). Bessel's inequality and
Proposition~\ref{e-conclusion} give
\begin{equation}\label{f-discrepancy}
 \sum_{X_0<n\le 2X_0}|\widehat{D^2}(n)|^2
 \le \int_{\T}|D|^4\ll_\eps Q^{19/4+\eps}.
\end{equation}

\subsection{The mixed term}

On the cells of denominator \(q\), split the displacements \(\beta\)
by \(W\le1+Y|\beta|<2W\) for dyadic \(W\ge1\). We have
\(W\ll Q/q\) by \eqref{a-width} and
\(|M_0|\lsim Y/(qW)\) by \eqref{a-geometric}.
On this part of the cells, \(D=D_{q,c}(\beta)\). For fixed \(q,W\)
the integral of \(|M_0D|^2\) is therefore at most
\[
 Q^{o(1)}\frac{Y^2}{q^2W^2}
 \sum_{c\in U_q}\int_{|\beta|\le2W/Y}|D_{q,c}(\beta)|^2\,d\beta
 \lsim \frac{Y^2}{qW}
\]
by Lemma~\ref{a-grid} with \(h=q\) and \(\Delta=2W/Y\in[1/Y,1/8]\)
for large \(Y\), enlarging the sum to all residues.
Summing first over \(W\), then over \(q\),
gives \(\int_\T |M_0D|^2\lsim Y^2\).

\subsection{The model and the singular series}

Extend each translated square to the whole circle and set
\[
 G(\theta)=\sum_{q\le Q}\frac{\mu(q)^2}{\varphi(q)^2}
                   \sum_{c\in U_q}T(\theta-c/q)^2 .
\]
We claim \(|G-M_0^2|\lsim Q^2\) uniformly. At a fixed \(\theta\)
the term from its own cell cancels. Every remaining fraction has
\(\lambda=qQ\norm{\theta-c/q}\ge1/2\) by \eqref{a-width}. For
\(R\le q<2R\) and \(W\le\lambda<2W\), with \(R,W\) dyadic, the
fractions lie within \(2W/(RQ)\) of \(\theta\) and are spaced at
least \(1/(4R^2)\) apart. Thus their number is \(O(1+WR/Q)\).
By \eqref{a-geometric} each contributes in absolute value at most
\(Q^{2+o(1)}/W^2\). Summing over \(W\ge1/2\) and \(R\le Q\)
proves the claim. In particular
\[
 \int_\T |G-M_0^2|^2\lsim Y^2 .
\]

By translation, since \(c_q(-n)=c_q(n)\),
\[
 \widehat G(n)=(n-1)\mathfrak S_Q(n),\qquad
 \mathfrak S_Q(n)=\sum_{q\le Q}\frac{\mu(q)^2 c_q(n)}{\varphi(q)^2}.
\]
For a squarefree \(q\), put \(d=(q,n)\), \(q=dk\).
Then \((d,k)=1\), so \eqref{a-reduce} gives
\[
 \frac{|c_q(n)|}{\varphi(q)^2}=\frac1{\varphi(d)\varphi(k)^2}.
\]
The divisor bound gives \(k/\varphi(k)\ll_\eta k^{\eta/2}\)
for each \(0<\eta<1\), whence
\(\sum_{k>T}\varphi(k)^{-2}\ll_\eta\min(1,T^{-1+\eta})\)
for \(T>0\). The full series \(\mathfrak S(n)\) thus converges
absolutely, with \(|\mathfrak S(n)|\ll\sum_{d\mid n}1/\varphi(d)\lsim1\).
For the tail we obtain
\[
 |\mathfrak S(n)-\mathfrak S_Q(n)|
 \le\sum_{d\mid n}\frac1{\varphi(d)}
                     \sum_{k>Q/d}\frac1{\varphi(k)^2}
 \ll_\eta Q^{-1+\eta}\sum_{d\mid n}\frac d{\varphi(d)}
 \lsim Q^{-1+\eta}.
\]
Since \(\eta\) is arbitrary, the tail is \(\lsim Q^{-1}\). Thus
\[
 \sum_{X_0<n\le2X_0}|\widehat G(n)-n\mathfrak S(n)|^2
 \lsim Y(1+Y/Q)^2\ll Y^2 .
\]

Applying Bessel's inequality to \(M_0D\) and \(G-M_0^2\) and
combining the bounds by Cauchy--Schwarz with \eqref{f-discrepancy}
gives
\begin{equation}\label{f-convolution}
 \sum_{X_0<n\le 2X_0}
 |R(n)-n\mathfrak S(n)|^2
 \ll_\eps X_0^{19/8+\eps},
\end{equation}
as \(Q\asymp X_0^{1/2}\) and the loss in \eqref{f-discrepancy}
can be taken arbitrarily small. Increasing the constant covers
bounded \(X_0\).

%% file: src/exceptional.tex
\subsection{The exceptional set}
Equation~\eqref{f-convolution} proves Theorem~\ref{thm-main}.
To prove Corollary~\ref{intro-exceptions}, note that Ramanujan sums are multiplicative in the
modulus by the Chinese remainder theorem. At a prime $p$,
$c_p(n)$ equals $p-1$ when $p\mid n$ and $-1$ otherwise.
Absolute convergence thus factors the singular series at an even integer $n$ as
\[
  \mathfrak S(n)
    =2\prod_{p>2}\left(1-\frac{1}{(p-1)^2}\right)
       \prod_{\substack{p\mid n\\p>2}}\frac{p-1}{p-2}.
\]
In particular it is bounded below by an absolute positive constant.
At an exceptional even integer every nonzero summand of $R(n)$
involves a prime power of exponent at least two. There are at most
$O(\sqrt n\log n)$ such powers up to $n$, and the other summand
is determined once the power and its position are chosen. Thus
$R(n)\ll\sqrt n\log^3 n$, so $|R(n)-n\mathfrak S(n)|\gg n$ for all
sufficiently large exceptional $n$. Dividing \eqref{intro-main}
by a constant times $X_0^2$ and summing over dyadic intervals proves
the corollary.

\section*{Authorship and verification}
Tianbao Zhou, Lutong Zou and Kairui Yang share equal authorship.
Tong Yang is the corresponding author. Human review of the mathematical
arguments is pending. We invite independent review.

\paragraph{AI tools.}
GPT was used to develop the argument, write the manuscript and produce
the accompanying Lean and Python files. Claude contributed to the
earlier circle-method framework and reviewed the proof and the scope
of the formalization. Gemini worked on an earlier formulation of the
problem. AI systems generated the arguments and the text.

\paragraph{Formal statement.}
The Lean~4 theorem \texttt{CombinedAudit.paper\_bounds\_of\_grh}
proves Theorem~\ref{thm-main} and Corollary~\ref{intro-exceptions}
from primitive Dirichlet GRH for every \(\varepsilon>0\). The proof
chooses a smooth nonincreasing cutoff internally. In particular,
neither a fourth moment nor a counting estimate is an additional
hypothesis. The file \texttt{checks/ExplicitEndpoint.lean} writes out
the zero condition in the open critical strip, the Ramanujan series
over positive moduli with the positive exponential phase, the sum
over all integers in \((X_0,2X_0]\), and the exceptional set defined
using two not necessarily distinct primes.

\paragraph{Comparison of proofs.}
The formal argument proves the two conclusions without following
every intermediate lemma verbatim. It obtains the folded estimate
on translates of the \(4X_0\)-point grid by Abel summation, with a
fourth power of the logarithm before absorption. A test on arbitrary
subsets of the factors leaves exactly five individual factors of
width greater than \(Y^{1/8}\). The prime extraction uses an ordered
prime factorization with multiplicities. Two integer comparisons
enforce the original dyadic window. The sampling step then counts
all observations in the selected prime band before removing cells
of high multiplicity.

For the selected prime band \([S,2S)\) put \(B=Y/S\). The formal argument divides
the circle into \(\lceil1024B\rceil\) half-open cells. This refinement
makes the integer determinant for paths with the same ordered
endpoints have absolute value less than one, since \(S^5\le Y\).
The proof selects a single graph with a joint bound on its order
and average outdegree, and discards pairs for which either endpoint
weight is at most \(S^3\). The two row contributions
contradict a strict excess. This proves the count
\texttt{Goldbach19.Boxes.five\_count}, which closes the argument
on the translated grids. The Fourier coefficient estimate then
gives the mean square at integer scales and hence at real scales.

\paragraph{Verification.}
The project was rebuilt with Lean~4.36.0. The proof of the main
implication depends only on propositional extensionality, classical
choice and quotient soundness as logical axioms. GRH is an explicit
premise of the theorem. The same proof export was checked with
\texttt{leanchecker}, \texttt{leanchecker-paranoid}, Nanoda and
Lean4Lean. This verifies the formal implication, not GRH or every
sentence of the exposition. The source and instructions are at
\url{https://github.com/czynb666/goldbach-19-8}.

\smallskip
\noindent
Copyright 2026 Tianbao Zhou, Lutong Zou, Kairui Yang, Xu Miao and Tong Yang.
This work is distributed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International license}.